\documentclass[11pt,a4paper,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[sc]{mathpazo}
\usepackage{amsmath,mathtools,enumitem,needspace,amssymb,amsthm,booktabs,microtype,xcolor,fancyhdr,titlesec}
\usepackage[margin=26mm,top=26mm,bottom=26mm,headheight=15pt,headsep=8mm]{geometry}
\definecolor{ink}{HTML}{000000}
\definecolor{teal}{HTML}{006762}
\usepackage[colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
pdftitle={Complex hyperplane arrangements with the Hirzebruch property},
pdfauthor={Martin de Borbon and Dmitri Panov}]{hyperref}
\titleformat{\section}{\large\bfseries\color{ink}}{\thesection}{.65em}{}
\titlespacing*{\section}{0pt}{12pt}{6pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\PP}{\mathbb P}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\step}[1]{\par\smallskip\noindent\textbf{#1}\enspace}
\newcommand{\secset}{X_L}
\numberwithin{equation}{section}

\newcommand{\ii}{\mathrm i}

\newcommand{\arxiv}[1]{\mbox{\href{https://arxiv.org/abs/#1}{arXiv:#1}}}
\titleformat{\subsection}{\normalsize\bfseries}{\thesubsection.}{.5em}{}
\titlespacing*{\subsection}{0pt}{11pt plus 2pt minus 1pt}{5pt}
\titlespacing*{\paragraph}{0pt}{7pt plus 2pt minus 1pt}{.55em}
\setlist{itemsep=2pt,topsep=4pt}
\title{Complex hyperplane arrangements\\[2pt]with the Hirzebruch property}
\author{Martin de Borbon \and Dmitri Panov}
\date{}
\makeatletter
\renewcommand{\maketitle}{%
  \thispagestyle{plain}
  \begingroup
  \centering
  {\LARGE\bfseries\@title\par}
  \vspace{9pt}
  \def\and{&\large}%
  \small
  \begin{tabular}{@{}c@{\hspace{2.5em}}c@{}}
    \large\@author\\[2pt]
    Department of Mathematical Sciences & Department of Mathematics\\
    Loughborough University, UK & King's College London, UK
  \end{tabular}\par
  \endgroup}
\makeatother
\begin{document}
\maketitle
\begin{abstract}
Answering a question posed by Hirzebruch in 1985, we prove that every
arrangement of $3d$ lines in $\mathbb{CP}^2$ in which each line meets
the others in exactly $d+1$ points is projectively equivalent to a
reflection arrangement. The same holds for essential irreducible
arrangements of $N$ hyperplanes in $\mathbb{CP}^n$, $n\ge2$, in which
each hyperplane meets the others in exactly $N+1-2N/(n+1)$ distinct
subspaces of codimension two.

We deform the polyhedral K\"ahler metric of the line arrangement to a
Fubini--Study metric by the parabolic Kobayashi--Hitchin correspondence.
Two flat foliations on the tangent plane give logarithmic equilibrium
for all pencils and a classification for up to seven lines. We prove
geometrically that a point of multiplicity at least eight forces the
arrangement to belong to one of the two monomial families.
Appendix~\ref{appendix} characterises reflection arrangements in all
ranks by their pencils.
\end{abstract}

\section{Introduction}\label{intro}
An arrangement of $3d$ distinct lines in $\mathbb{CP}^2$ has the
\emph{Hirzebruch property} if each line meets the other lines in exactly
$d+1$ distinct points. Hirzebruch asked whether his list of such
arrangements, apart from the triangle, was complete \cite[\S3]{Hir}.
We give an affirmative answer by proving the following conjecture
\cite[Conjecture~5.1]{Panov}.
\begin{theorem}\label{main}
Every complex line arrangement with the Hirzebruch property is
projectively equivalent to the full mirror arrangement of a finite
unitary reflection group.
\end{theorem}

Theorem~\ref{main} was proved for real arrangements in
\cite[\S4]{Panov}. For $d\ge2$ both proofs start with the polyhedral
K\"ahler metric on $\mathbb{CP}^2$ with cone angle $2\pi(1-1/d)$
along each line \cite{PK,Panov}. The key step in the real case
was to show that the lines divide $\mathbb{RP}^2$ into isometric
triangles for the induced metric \cite[Corollary~4.7]{Panov}.
In the complex case we deform the polyhedral K\"ahler metric to a
Fubini--Study metric and use this family to recover the reflections.

A unitary reflection is a nonidentity unitary transformation fixing a
hyperplane pointwise. We call this hyperplane its \emph{mirror}
and use the same term for its projectivisation. For $d=1$ the arrangement is a triangle. For $d\ge2$ the
group in Theorem~\ref{main} can be taken to be irreducible. Conversely,
the mirrors of every irreducible finite unitary reflection group in
dimension three have the Hirzebruch property
\cite[Lemma~7.26 and Proposition~7.27]{DPMY}.

The classification of Shephard and Todd \cite[Table~VII]{ST} gives
two families and five exceptional arrangements \cite[\S5]{Panov}. We write
\[
 F_m=(x^m-y^m)(y^m-z^m)(z^m-x^m).
\]
\begin{center}
\small
\renewcommand{\arraystretch}{1.03}
\begin{tabular}{@{}llr@{}}
\toprule
Arrangement & Group & Lines\\
\midrule
$F_m=0$, $m\ge2$ & $G(m,m,3)$ & $3m$\\
$xyzF_m=0$, $m\ge2$ & $G(m,1,3)$ & $3m+3$\\
\midrule
Icosahedral & $G_{23}=H_3$ & 15\\
Klein & $G_{24}$ & 21\\
Hesse & $G_{25}$ & 12\\
Extended Hesse & $G_{26}$ & 21\\
Valentiner--Wiman & $G_{27}$ & 45\\
\bottomrule
\end{tabular}
\end{center}

For every proper divisor $p$ of $m$, $G(m,p,3)$ has the same
mirrors as $G(m,1,3)$ \cite[\S4.2]{DPR}.

\newpage
\subsection*{Higher dimensions}

Let $\mathcal H$ be an arrangement of $N>n+1$ distinct hyperplanes in
$\mathbb{CP}^n$, with $n\ge2$. Write $b(H)$ for the number of distinct
subspaces $H\cap H'$ as $H'$ ranges over the other hyperplanes.
The arrangement is \emph{essential} if its defining forms span the
dual space and \emph{irreducible} if they cannot be partitioned into
two nonempty sets whose spans form a direct sum. It is \emph{stable}
if every nonempty proper intersection of codimension $s$ is contained
in fewer than $sN/(n+1)$ hyperplanes.

Put
\[
                       D=N+1-\frac{2N}{n+1}.
\]
For $n=2$ and $N=3d$ we have $D=d+1$. In the following generalisation
of Theorem~\ref{main} it suffices to assume that each hyperplane
meets the others in \emph{at most} $D$ distinct subspaces of
codimension two.

\begin{theorem}\label{mainhigher}
Suppose that $\mathcal H$ is essential and irreducible and that
$b(H)\le D$ for every $H\in\mathcal H$. Then $\mathcal H$ is stable
and $b(H)=D$ for every $H$. Moreover, $\mathcal H$ is projectively
equivalent to the full mirror arrangement of an irreducible finite
unitary reflection group.
\end{theorem}

A stable arrangement with $b(H)=D$ for every $H$ is called a
\emph{stable Hirzebruch arrangement} \cite[\S7.2]{DPMY},
\cite[\S1.3]{DPn}. Equivalently, $\mathbb{CP}^n$ admits a polyhedral
K\"ahler metric singular precisely along $\mathcal H$ with cone angle
$2\pi(1-\frac{n+1}{N})$ along every hyperplane
\cite[Theorem~1.1]{DPn}, \cite[Corollaries~4.1 and~4.3]{DPbalance}.
Stability implies essentiality and irreducibility, so
Theorem~\ref{mainhigher} applies. Conversely, the mirrors of every
irreducible finite unitary reflection group form a stable Hirzebruch
arrangement \cite[Lemmas~7.25 and~7.26]{DPMY}.

In Section~\ref{end} we first deduce stability from the incidence
bound. Every irreducible localisation of rank three is then a
Hirzebruch arrangement of lines \cite[Corollaries~4.1 and~4.4]{DPbalance}.
By the \emph{pencil} at an intersection of codimension two we mean
the hyperplanes of the arrangement containing it. We show that every
pencil of at least three hyperplanes occurs in such a localisation. Theorem~\ref{main} and the local characterisation
of reflection arrangements in Appendix~\ref{appendix} then give the
classification in all dimensions.

\subsection*{The idea of the proof of Theorem~\ref{main}}

\paragraph{Recovering the reflections.}
Fix a Fubini--Study metric on $\mathbb{CP}^2$. At an intersection
point $p$ we identify the lines of the pencil with their tangent
lines in $T_p\mathbb{CP}^2$. A reflection in a line $H$ of the
arrangement fixes every point of $H$. Its differential at each
intersection point $p\in H$ determines its action on the lines
through $p$. Thus we can check whether the reflection preserves
the arrangement one pencil at a time.

We call the pencil at $p$ a \emph{reflection pencil} if its tangent
lines are precisely the mirrors of a finite unitary reflection group
in $T_p\mathbb{CP}^2$. Suppose that, for a \emph{single} Fubini--Study
metric, every pencil of the arrangement is a reflection pencil.
Then the whole arrangement is a reflection arrangement
(Theorem~\ref{localmirrors} in Appendix~\ref{appendix}).

\paragraph{The Fubini--Study metric of a Hirzebruch arrangement.}
For a pencil of lines $L_1,\ldots,L_n$ in a Hermitian plane, let $P_i$
be orthogonal projection onto the normal line $L_i^\perp$.
We call the pencil
\emph{balanced} if
\[
                       \sum_{i=1}^n P_i=\frac n2 I.
\]
Every reflection pencil is balanced. Indeed, each reflection permutes
the lines of the pencil and hence commutes with $\sum_i P_i$.
The sum therefore preserves every line of the pencil. If $n\ge3$,
the sum is a scalar multiple of the identity, and taking the trace
gives the formula. If $n=2$, a reflection in either line preserves
the other, so the two lines are orthogonal.

\Needspace{7\baselineskip}
The results on the Hirzebruch quadratic form in
\cite[Theorem~A and Corollaries~4.1 and~4.3]{DPbalance}
give the following geometric characterisation of the Hirzebruch property.

\begin{quote}
\itshape
An essential irreducible line arrangement in $\mathbb{CP}^2$ has the
Hirzebruch property if and only if there is a Fubini--Study metric
for which the pencils at all intersection points are balanced.
With the holomorphic sectional curvature normalised to $4$, this
metric is unique.
\end{quote}

We recall the proof of existence and uniqueness in Section~\ref{unit}
and give a direct proof of the converse in Section~\ref{normals}.

Thus we already know in which metric to look for the reflections.
At a double point the two lines are orthogonal, and at a triple point
the three lines make angles of $\pi/3$ with one another. At points of
higher multiplicity, however, balance leaves considerable freedom.
Consider, for instance, four lines in a real plane. Balance says that
they form two perpendicular pairs. One pair can rotate freely relative
to the other.

\paragraph{Deforming the flat metric.}
For $d\ge2$ we now have two distinguished metrics on $\mathbb{CP}^2$,
the polyhedral K\"ahler metric and the Fubini--Study metric of
\cite{DPbalance}. We join them by a family of spherical metrics,
increasing the cone angle along each line from $2\pi(1-1/d)$ to $2\pi$.
Here \emph{spherical} means locally isometric, away from the lines,
to a positive multiple of the Fubini--Study metric.

Varying the metric imposes further restrictions on the pencils.
In the example of four real lines we
shall see that each perpendicular pair must bisect the angles of
the other. The four lines are then equally spaced, at angles of $\pi/4$.

\paragraph{Scaling the Dunkl connection.}
At a point $p$ of multiplicity $n\ge3$, let $\ell_i$ be the equations
of the $n$ tangent lines in $T_p\mathbb{CP}^2$ and $P_i$ the orthogonal
projections onto their normal lines in the Fubini--Study metric.
Consider the family of Dunkl connections
\[
             \nabla_t=\mathrm d-\frac{2t}{n}
                         \sum_i P_i\,\mathrm d\log\ell_i .
\]
Balance implies that these connections are flat for every $t$.
The crucial point is that we can \emph{keep the projections fixed}
and vary only $t$, and still have unitary monodromy for every
sufficiently small $t>0$. In other words, the monodromy preserves
a positive definite Hermitian form, which may depend on $t$.
We call a balanced pencil with this property \emph{admissible}.

\paragraph{Why the pencils are admissible.}
A single polyhedral K\"ahler cone imposes little restriction on
its singular lines. For instance, any four distinct lines through
the origin in $\C^2$ admit such a cone with any common angle between
$\pi$ and $2\pi$, by Troyanov's theorem \cite[Theorem~C]{Troyanov}
and the cone construction of \cite[Theorem~1.8]{PK}.
To see why we can keep the projections fixed as the angles vary,
we use the fact that all the pencils come from one arrangement
in $\mathbb{CP}^2$.

On $\C^3$ we have a single Dunkl connection with residues $P_i/d$,
where $P_i$ now projects onto the normal line $H_i^\perp$ of the
plane $H_i$ representing the $i$th line. Multiplying all residues by $s$ preserves flatness.
We prove that the resulting connection has unitary monodromy for
$0<s<1$ (Theorem~\ref{deformation}). Projectivising the Euler field
in a parallel unitary frame gives, after rescaling, a family of
spherical metrics of holomorphic sectional curvature $4(1-s)$
and cone angle $2\pi(1-s/d)$ along each line. The deformation
from the flat metric to the Fubini--Study metric corresponds to
decreasing $s$ from $1$ to $0$.
At each point of multiplicity $n$ the transverse connection
is precisely $\nabla_t$ with $t=ns/(2d)$. It inherits unitarity from
the global connection (Corollary~\ref{unitary}).

To prove unitarity we twist by a unitary character and descend to
the middle term of the Euler sequence
\[
  0\longrightarrow\mathcal O\longrightarrow
     \mathcal O(1)^{\oplus3}\longrightarrow T\mathbb{CP}^2
     \longrightarrow 0 .
\]
At $s=0$ the three summands have identical parabolic weights.
For small positive $s$ a direct degree estimate gives parabolic
stability of the middle term. This suffices for the classification.
To prove stability on the whole interval $0<s<1$ we use the flat
metric on the quotient at $s=1$. The Kobayashi--Hitchin
correspondence then gives a unitary connection. The double and triple
points force this connection to coincide with the twisted Dunkl
connection (Lemma~\ref{fixedres}).

\paragraph{Classification of multiple points via flat foliations.}
The deformation gives a parallel Hermitian form for $\nabla_t$
when $0<t<n/(2d)$. Even for the original flat metric we have
$t=n/(2d)<1$, since $n\le d+1<2d$. The key is to continue the
forms to \emph{all real values of $t$}. They remain nonzero but
may lose positive definiteness.

We call a foliation \emph{flat} for $\nabla_t$ if its tangent line
field is parallel for this connection. We use an observation of
Couwenberg, Heckman and Looijenga \cite[\S1.2, p.~79]{CHL}.
When a parallel Hermitian form drops to rank one, its kernel
defines such a foliation. At the first positive value where this
happens, $t=1$, we obtain the radial foliation. At the second,
$t=n-1$, we show that the leaves are given by
$\ell_1\cdots\ell_n=\mathrm{const}$.

The $n$ tangent directions are points of the projective line
$\PP(T_p\mathbb{CP}^2)\cong\mathbb{CP}^1$. We identify this line with the round
unit sphere, so that spherical distance is twice the angle between
the corresponding tangent lines (Section~\ref{pencils}).
For the foliation at $t=n-1$ to be parallel, these points
must be in logarithmic equilibrium on the sphere
(Proposition~\ref{fekete}).

To see what we gain, return to the four real lines. On the sphere
they give two antipodal pairs $\{\pm q,\pm r\}$. Up to a constant
their logarithmic potential is $2\log(1-(q\cdot r)^2)$. Varying
the angle between $q$ and $r$ shows that at equilibrium $q\cdot r=0$.
The four points form a square, so the four lines make successive
angles of $\pi/4$.

To treat larger pencils we use a second constraint.
For some $t<0$ we find another parallel foliation, given by
a homogeneous polynomial vector field of degree $k$. Each line
is tangent or orthogonal to it. If $j$ lines are tangent, then
$k+j\le\lfloor n/2\rfloor$ (Section~\ref{sec:neg}).

Together the two foliations give a short list of admissible pencils
of at most seven lines (Theorem~\ref{thm:list}). The corresponding
points on the sphere form a regular polygon on a great circle,
possibly together with both poles, or a regular polygon on a
latitude together with one pole. For example, the regular tetrahedron
is an equilateral triangle at height $-1/3$ together with the north pole.

\paragraph{The exceptional family.}
A reflection in a line acts on the sphere by a rotation about the
corresponding point. All pencils on the list are reflection pencils
except for a regular $m$-gon at height $-1/m$ together with the north
pole, $4\le m\le6$ (Section~\ref{recognition}). Every symmetry fixes
the pole, so no nontrivial rotation about a vertex preserves the set.

\paragraph{Why seven lines suffice.}
The arrangements $F_m=0$ have points of arbitrarily high multiplicity.
Yet we need the classification only up to seven lines. For larger
pencils we use just balance and the positions of the other lines of
the arrangement. This is easiest to see in the dual projective plane.

Let $X$ be the set of points dual to the lines of the arrangement.
Using the Hermitian metric, we identify the point dual to $\PP(H)$
with $\PP(H^\perp)$. A line $L$ containing at least
two points of $X$ is called a \emph{secant}. Write $X_L=X\cap L$.

Each secant $L$ is itself a projective line. When we identify it
with the unit sphere, the points of $X_L$ are antipodal to the
tangent directions of the corresponding pencil. By balance their
centre of mass is the origin.

Two points of $X$ are \emph{close} if their spherical distance on
the secant they span is at most $\pi/3$. A secant is \emph{separated}
if it contains no close pair. We use the local classification only
when $L$ is separated and $|X_L|\le7$. Of the exceptional polygons
with one pole, only the square and pentagon are separated. We prove
that \emph{every separated secant contains at most seven points of
$X$} and that \emph{a single close pair forces the whole arrangement
to be $F_m=0$ or $xyzF_m=0$ with $m\ge6$}.

\paragraph{A point nearest to a secant.}
Fix a secant $L$. Among the points of $X$ outside $L$, choose a
point $x$ nearest to $L$ in the Fubini--Study metric. For \emph{every} $p\in X_L$, the point $x$
is a nearest neighbour of $p$ in $X\cap px$, where $px$ denotes
the line through $p$ and $x$. Indeed, along $px$ the sine of the
distance to $L$ is proportional to the sine of the distance to $p$
(Lemma~\ref{nearest}). For unit representatives put
$b_p(x)=|\langle p,x\rangle|^2$. By balance on $px$, this number
is zero or at least $1/4$.

Let $L$ vary over secants with a close pair, a square or pentagon
with one pole, or at least eight points of $X$. If $\alpha$ is the
distance from $x$ to $L$, we minimise $\sin^2\alpha$ over $(L,x)$,
with a factor of $5/4$ for the square with one pole.

If $px$ also occurs in this minimisation, we can interchange the
secants. For instance, if both contain a close pair, every
$q\in X_L$ distinct from $p$ is at distance at least $\alpha$ from
$px$. Computing the Gram determinant of $p,q,x$ in two ways gives
$b_p(x)\ge b_p(q)$. When $px$ lies outside the chosen classes,
a nontrivial rotation about $p$ preserves $X\cap px$. We can
apply the same estimates to the images of $x$, all at distance
$\alpha$ from $L$.

\paragraph{Large separated secants.}
Suppose $L$ is separated and $|X_L|\ge8$. Let $r$ be the antipode
of the projection of $x$ on $L$. If $\alpha<\pi/4$, the bound on
$b_p(x)$ gives an open spherical cap about $r$ of radius greater
than $\pi/3$ containing no point of $X_L$ except possibly $r$.
Each $p\in X_L$ on its boundary gives an equilateral triple on $px$,
hence a second cap tangent to the first at $p$. As $x$ ranges over
the points nearest to $L$, at least one of the resulting caps has
its centre outside $X_L$. Taking this centre as north pole, we show
that every point of $X_L$ lies on the boundary of the cap or in the
southern hemisphere. Comparing azimuths and using balance, we find
at least three points on the boundary. The gaps between the azimuths
of all the points then add up to more than a full turn
(Section~\ref{large}).

\paragraph{How the two monomial families arise.}
Combining these comparisons with balance on $L$ gives
$\alpha\ge\pi/4$ (Sections~\ref{choice}--\ref{large}).
The average of $b_p(x)$ over $p\in X_L$ is then
$\tfrac12\cos^2\alpha\le1/4$. We show that some $b_p(x)=1/4$,
so $px$ carries an equilateral triple. The half-turn about $p$
exchanges $x$ with the third point $x'$. For every $q\in X_L$,
\[
 b_q(x)+b_q(x')=\frac12+\cos(2\alpha)\big(1-b_p(q)\big).
\]
If $\alpha>\pi/4$, the sum is less than $1/2$ for $q\ne p$.
Since each nonzero summand is at least $1/4$, every such $q$ must
be orthogonal to $x$ or $x'$. This accounts for at most two points,
whereas $X_L$ contains at least three points besides $p$.

Thus $\alpha=\pi/4$ and $b_q(x)$ is $0$, $1/4$ or $1/2$. Taking the
projection of $x$ as north pole, we find that $X_L$ consists of
points on the equator, possibly together with both poles. This
excludes the one-pole case. It also excludes $|X_L|\ge8$ when $L$
is separated, since at most five points on the equator can have
pairwise distances greater than $\pi/3$.

Write $x=[1:0:-1]$ and the equatorial points as $[1:-\zeta:0]$
with $|\zeta|=1$. Normalise one of these phases $\zeta$ to $1$.
Completing equilateral triples gives $[0:1:-\zeta^{-1}]$ and then
$[1:0:-\eta/\zeta]$ for any two phases $\eta,\zeta$. Balance forces
the quotients to occur on $L$ as well. Thus the phases form a finite
subgroup of the circle, the $m$th roots of unity. Each coordinate
line carries a regular $m$-gon with $m\ge6$. By extremality every
nonzero coordinate of a unit representative has squared modulus
at least $1/2$, so every point of $X$ lies on a coordinate line.
Including or omitting the poles gives the two monomial families
(Section~\ref{phases}).

\paragraph{Choosing the orders of the reflections.}
In the remaining cases Theorem~\ref{localmirrors} applies. A half-turn
suffices except at tetrahedral vertices and poles of odd polygons.
Suppose $X_L$ is a tetrahedron. The orthogonal projection onto $L$
sends every point of $X\setminus L$ in its domain to the antipode of
a vertex. Around each vertex the antipodes of the other three form
an equilateral triangle. This forces the
rotation through $2\pi/3$ to preserve the configuration on every
secant through the vertex and leads to the two Hesse arrangements
(Appendix~\ref{tet}). Without a tetrahedron, an odd $m$-gon with
both poles forces $xyzF_m=0$ (Appendix~\ref{odd}).

\begingroup
\setlength{\abovedisplayskip}{6pt plus 1pt minus 1pt}
\setlength{\belowdisplayskip}{6pt plus 1pt minus 1pt}
\section{Deforming the flat metric}\label{unit}
Let $L_i=\PP(H_i)$ be the lines of a Hirzebruch arrangement in
$\PP(V)$, where $V=\C^3$ and $H_i=\ker\ell_i$. Assume $d\ge2$.
Write $M$ for the complement of the lines and $V^\circ$ for the
complement of the planes $H_i$. We start with the flat metric.

\begin{theorem}[{\cite[Theorem~2.4]{Panov}}]\label{flatPK}
There is a polyhedral K\"ahler metric $g_{\rm PK}$ on $\PP(V)$,
unique up to scale, flat on $M$ and with cone angle $2\pi(1-1/d)$
along each $L_i$.
\end{theorem}

\paragraph{The balanced metric.}
For an intersection point $p=\PP(U_p)$ let $n_p$ be the number
of lines through $p$. Some line misses $p$, since each line has $d+1$
intersection points. It meets the $n_p$ lines in distinct points,
so $n_p\le d+1<2d$. This excludes both a pencil and a pencil with
one extra line, so the arrangement is essential and irreducible.

By \cite[Theorem~A and Corollary~4.1]{DPbalance} there is a Hermitian
inner product on $V$, unique up to scale, for which the orthogonal
projections $P_i$ onto $H_i^\perp$ satisfy
\begin{equation}\label{balanceglobal}
 \sum_i P_i=dI,\qquad
 \sum_{i:\,p\in L_i}P_i=\frac{n_p}{2}P_{W_p},
 \qquad W_p=U_p^\perp ,
\end{equation}
where $P_{W_p}$ is orthogonal projection onto $W_p$.
Choosing a unit vector in $U_p$ identifies $T_p\PP(V)$ isometrically
with $W_p$ for the induced Fubini--Study metric. Under this
identification $T_pL_i$ corresponds to $H_i\cap W_p$ for $p\in L_i$.
Thus the second identity says that the pencil at $p$ is balanced.

We recall the argument of \cite[\S3]{DPbalance} in the plane.
Since $1<d$ and $n_p<2d$, the arrangement is stable. By the
Kempf--Ness theorem \cite[Proposition~2.5]{DPbalance} there is
a Hermitian inner product, unique up to scale, satisfying the
first identity in \eqref{balanceglobal}.

Put $S_p=\sum_{i:\,p\in L_i}P_i$. This operator vanishes on $U_p$
and has trace $n_p$ on the plane $W_p$. Hence
$\tr(S_p^2)\ge n_p^2/2$, with equality precisely when the second
identity in \eqref{balanceglobal} holds at $p$. Counting incidences
and ordered pairs of distinct lines gives
\[
 \sum_p n_p=3d(d+1),\qquad
 \sum_p n_p(n_p-1)=3d(3d-1),\qquad
 \sum_p n_p^2=12d^2 .
\]
Since each pair of distinct lines meets once,
\[
 \sum_p\bigl(\tr(S_p^2)-n_p\bigr)
 =\tr\Bigl(\Bigl(\sum_i P_i\Bigr)^2\Bigr)-3d
 =3d^2-3d=\sum_p\bigl(n_p^2/2-n_p\bigr).
\]
Thus equality holds at every point. Conversely, balance at every
point implies the first identity in \eqref{balanceglobal} by
\cite[Lemma~2.18]{DPbalance}. Hence the Fubini--Study metric in
which every pencil is balanced is unique.

\paragraph{The scaled Dunkl connection.}
Keeping these projections fixed, consider the family
\begin{equation}\label{globalconn}
                  D_s=\mathrm d-\frac{s}{d}\sum_i P_i\,\mathrm d\log\ell_i
                  \qquad\text{on } V^\circ .
\end{equation}
For $p\in L_i$, the projection $P_i$ commutes with
$S_p=(n_p/2)P_{W_p}$. These are the Kohno relations, so $D_s$ is flat
for every $s$ \cite[Lemmas~2.11 and~2.16]{DPbalance}. It is
torsion-free since $P_i$ kills $\ker\ell_i$. The question is
whether its monodromy preserves a positive Hermitian form.

\begin{theorem}\label{deformation}
\leavevmode
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every $0<s<1$ the monodromy of $D_s$ preserves a
positive definite Hermitian form.
\item Projectivising the Euler field in local parallel unitary
frames gives, after rescaling, spherical metrics $g_s$ on $M$
of holomorphic sectional curvature $4(1-s)$ and cone angle
$2\pi(1-s/d)$ along the lines.
At $s=0$ we obtain the Fubini--Study metric of the chosen inner
product. As $s\to1$ the metrics converge smoothly on compact subsets
of $M$ to $g_{\rm PK}$ up to scale.
\end{enumerate}
\end{theorem}

Part~\textup{(i)} gives the unitarity
of the pencils used in the classification (Corollary~\ref{unitary}).
Part~\textup{(ii)} describes the deformation as $s$ decreases
from $1$ to $0$.

The use of the parabolic Kobayashi--Hitchin correspondence for
metrics of constant holomorphic curvature was suggested in
\cite[p.~2250]{PK}, in connection with Simpson's work on
uniformisation \cite{Simpson}. For $0<s<1$ the existence of
the spherical metrics is a case of the conjecture in the
introduction to \cite{DPMY}. Indeed $(s/d)\mathbf1$ belongs to the
stable cone and to the kernel of the Hirzebruch quadratic form
\cite[Lemmas~7.11 and~7.12]{DPMY}.

\subsection{The Euler sequence and uniqueness of the connection}\label{eulersect}
To apply Kobayashi--Hitchin we first make $D_s$ descend to
the middle term of the Euler sequence.

Put $a=s/d$, $b=(1-s)/(3d)$ and $R_i=bI+aP_i$. The connection
\[
                \widehat D_s=\mathrm d-\sum_i R_i\,\mathrm d\log\ell_i
\]
differs from $D_s$ by a scalar form with purely imaginary periods.
Thus their monodromies differ by a unitary character. Moreover
$\sum_i R_i=I$, so $\widehat D_s$ descends to $V\otimes\mathcal O(1)$
on $\PP(V)$. Indeed, sections are represented by $V$-valued functions
homogeneous of degree one. Their covariant derivatives have the
same homogeneity and vanish in the radial direction.

Blow up the points with $n_p\ge3$. Write $\pi:Y\to\PP(V)$ for the
blow-up, $B_p$ for the exceptional curves, $A_i$ for the strict
transforms of the lines and $\mathcal L=\pi^*\mathcal O(1)$. On $Y$
we have the Euler sequence
\begin{equation}\label{EulerSeq}
 0\longrightarrow\mathcal O_Y\xrightarrow{\ e\ }
 \mathcal E=V\otimes\mathcal L\longrightarrow
 \mathcal T=\pi^*T\PP(V)\longrightarrow0 .
\end{equation}
The Euler line at a point over $[v]$ is $\C v$, with the factor
$\mathcal L$ understood.

Write the polar part as $-R\,\mathrm dz/z$. The residues of the
pullback of $\widehat D_s$ are $R_i$ on $A_i$ and
\[
        R_p=\sum_{i:\,p\in L_i}R_i
            =n_p b I+\frac{n_p a}{2}P_{W_p}
             \quad\text{on }B_p.
\]
The following table gives a subspace preserved by each residue and
the scalars by which it acts on that subspace and the quotient.
\begin{center}
\begin{tabular}{@{}cccc@{}}
\toprule
Divisor & Subspace & On the subspace & On the quotient\\
\midrule
$A_i$ & $H_i$ & $b$ & $b+a$\\
$B_p$ & $U_p$ & $n_p b$ & $n_p(b+a/2)$\\
\bottomrule
\end{tabular}
\end{center}

\begin{lemma}\label{fixedres}
For $0<s<1$ the pullback of $\widehat D_s$ is the unique flat
logarithmic connection on $\mathcal E$ with poles along the $A_i$
and $B_p$ and the residue data in the table.
\end{lemma}
\begin{proof}
The residues of either connection are constant matrices, since
$\operatorname{End}\mathcal E$ is trivial and each component of
the divisor is compact. A residue $R$ along $A_i$ acts by $b$ on
$H_i$ and by $b+a$ on $V/H_i$. Thus $(R-bI)/a$ is a rank-one
projection with kernel $H_i$.

Let $\Theta$ be the difference of the two connections and $T_i$
the difference of their residues along $A_i$. Then $T_i$ kills
$H_i$ and has image in $H_i$. The residue of $\Theta$ along
$B_p$ is $\sum_{i:\,p\in L_i}T_i$. Indeed, on a punctured
neighbourhood of $p$ in the plane subtract the logarithmic terms
of $\Theta$ along the lines through $p$. The remainder is
holomorphic and extends across $p$ by Hartogs' theorem. Pulling
back gives the claimed sum.

Fix a double or triple point $p$. We claim that the induced maps
$\overline T_i$ on $V/U_p$ for $p\in L_i$ have sum zero.
At a triple point this follows from the row for $B_p$ in the table.

At a double point the two residues of each connection commute by
flatness. After subtracting $bI$ and dividing by $a$ they induce
commuting rank-one projections with distinct kernels on $V/U_p$.
These are complementary, so again the differences sum to zero.

Thus each $\overline T_i$ vanishes, as in the uniqueness argument
for three lines \cite[\S4.2, (4.5)]{DP}. Indeed $\overline T_i$
kills $H_i/U_p$ and maps into it. Evaluate the sum on one such
line. The other terms, at most
two, take values in distinct lines, so vanish separately there.
Each already vanishes on its own line, hence is zero. The
remaining term is zero as well. Thus $\operatorname{im}T_i\subset U_p$.

On any $L_i$ there are $d+1$ intersection points and
\[
            \sum_{p\in L_i}(n_p-2)=(3d-1)-(d+1)=2d-2 .
\]
At most $d-1$ have multiplicity at least four. For two distinct
double or triple points $p,q$ on $L_i$ we therefore have
$\operatorname{im}T_i\subset U_p\cap U_q=\{0\}$. Now $\Theta$ descends
off the intersection points to a holomorphic matrix of one-forms
on the plane. It extends across those points and vanishes since
$\PP^2$ has no holomorphic one-forms.
\end{proof}

\subsection{Unitarity of the scaled connection}\label{unitproof}
Use the subspaces and weights in the table to define a parabolic
bundle $\mathcal E_s$ for $0\le s\le1$. The subspaces are tensored
with $\mathcal L$. Our convention is that a vector of weight
$\lambda$ in an adapted frame has norm of order $|z|^{-\lambda}$
near a smooth point of $z=0$. All weights are in $[0,1)$ since
$n_p<2d$. The divisor has simple normal crossings. At a crossing
the two residues commute and are simultaneously diagonalisable.
A common eigenbasis splits both filtrations locally.

\Needspace{9\baselineskip}
\begin{lemma}\label{interpolation}
For $0<s<1$ the bundle $\mathcal E_s$ is parabolically stable
for a common ample polarisation and has vanishing first and
second parabolic Chern characters.
\end{lemma}
\begin{proof}
\step{Chern characters.}
Put $h=c_1(\mathcal L)$ and let $D$ run over all the components
$A_i,B_p$, with residues $R_D$. We have the matrix identity
\[
 \sum_D R_D[D]=\sum_i R_i\left([A_i]+\sum_{p\in L_i}[B_p]\right)
              =h\sum_i R_i=hI ,
\]
where the inner sum is over the blown-up points on $L_i$.
For $j=1,2$ the formulas of \cite[(5.1)--(5.3)]{DPn} give
\[
 \operatorname{par\!{-}ch}_j(\mathcal E_s)
   =\frac1{j!}\tr\left[\left(hI-\sum_D R_D[D]\right)^j\right]=0 .
\]
Indeed, the flags come from fixed subspaces of $V$ by tensoring
with $\mathcal L$, so each graded bundle on $D$ is a sum of copies of $\mathcal L|_D$. At a crossing the sum of the products of the two
weights in a common eigenbasis is $\tr(R_D R_{D'})$.

\step{Parabolic degrees.}
Let $H=Nh-\sum_p[B_p]$ with $N$ a sufficiently large integer,
so that $H$ is ample. For a saturated subsheaf
$\mathcal F\subset\mathcal E$ of rank $r=1$ or $2$, put
$\mathcal G=\mathcal F\otimes\mathcal L^{-1}\subset V\otimes\mathcal O_Y$.
We claim that
\[
 \operatorname{par\!{-}deg}_{s,H}(\mathcal F)
   =\deg_H\mathcal G+s\,c(\mathcal F),\qquad c(\mathcal F)\le rN .
\]
Indeed, the common parts $b$ and $n_pb$ of the weights give the class
\[
 b\sum_i[A_i]+b\sum_p n_p[B_p]=3db\,h=(1-s)h.
\]
Subtracting $r$ times this class from $c_1(\mathcal F)$ leaves
$c_1(\mathcal G)+rs h$. The remaining weights $a$ and $n_p a/2$
are nonnegative and proportional to $s$. Their multiplicities in
$\mathcal F$ are determined by the flags at the generic point of each divisor. Subtracting their contributions
and using $h\cdot H=N$ proves the claim.

The integer $\deg_H\mathcal G$ is nonpositive. Indeed, the coordinates
of the determinant map
$\det\mathcal G\to\bigwedge^r V\otimes\mathcal O_Y$
are sections of $(\det\mathcal G)^*$, and at least one is nonzero.
If the degree is zero, this section vanishes nowhere by ampleness
and all the others are constant multiples of it. Thus the generic
fibre has constant Pl\"ucker coordinates. By saturation,
$\mathcal G=U\otimes\mathcal O_Y$ for a fixed subspace $U\subset V$.

\step{Subbundles of the form $U\otimes\mathcal L$.}
Fix a subspace $U\subset V$, put $\mathcal F=U\otimes\mathcal L$
and let $m$ be the number of $H_i$ containing $U$. The extra weight $s/d$ occurs once for each
$H_i$ that does not contain $U$. Since $H\cdot A_i=N+O(1)$ and
$H\cdot B_p=1$, we have
\[
                 c(\mathcal F)=N\left(r-\frac{3d-m}{d}\right)+O(1).
\]
The error is uniform in $U$, since only finitely many multiplicities
of the weights can occur. For $r=1$ we have $m\le d+1$, and for
$r=2$ we have $m\le1$. In both cases the coefficient of $N$ is
strictly negative. Taking $N$ sufficiently large gives negative
parabolic degree for every such $\mathcal F$ and every $0<s\le1$.

\step{Stability for small positive $s$.}
For all other subsheaves we have $\deg_H\mathcal G\le-1$, so
\[
       \operatorname{par\!{-}deg}_{s,H}(\mathcal F)
           \le -1+2Ns<0 \qquad\text{for }0<s<1/(2N).
\]
This proves stability for small positive $s$ without using the flat
metric at $s=1$.

\step{Stability on the whole interval.}
At $s=1$ the Euler line has weight zero everywhere and the quotient
in \eqref{EulerSeq} has the parabolic structure of
$g_{\rm PK}$ \cite[\S\S7.2--7.5]{PK}. Along $A_i$ the subspace $H_i/\C v$ represents
$TL_i$ and has weight zero, with quotient of weight $1/d$.
Along $B_p$ the entire quotient has weight $n_p/(2d)$.
At a crossing the Euler line is contained in both weight-zero
subspaces, so a local frame splitting the flags can begin with
$e$. The flag along $A_i$ is also the one in de Borbon's parabolic
structure on Tian's extension \cite[Definition~5.1]{BorbonKE}.

For all sufficiently large $N$, $\mathcal T$ with these weights
is stable of degree zero for the polarisation $Nh-\sum_p[B_p]$
\cite[Theorem~7.3]{PK}. The weights on the lines sum to $3$ and
their sum at each point is less than $2$. Thus $\mathcal E_1$ is
semistable as an extension of two stable bundles of slope zero.

For a saturated subsheaf with $\deg_H\mathcal G<0$ the parabolic
degree is strictly negative at $s=0$ and nonpositive at $s=1$.
Since it is affine in $s$, it is strictly negative for $0<s<1$.
The case $\mathcal F=U\otimes\mathcal L$ was treated above.
This proves the lemma.
\end{proof}

\Needspace{10\baselineskip}
\paragraph{The parabolic Kobayashi--Hitchin correspondence.}
We use Mochizuki's correspondence \cite{Moc} in the following
logarithmic form, as stated in
\cite[Definition~6.8 and Theorem~6.9]{PK} and
\cite[Definition~5.1 and Theorem~5.2]{DPn}.

\begin{quote}\itshape
Let $E_*$ be a parabolic bundle on a smooth complex projective
surface with a simple normal crossings divisor. Suppose its flags
split locally, its weights lie in $(0,1)$ and it is stable with
respect to an ample class. If $\operatorname{par\!{-}c}_1(E_*)=0$
and $\int\operatorname{par\!{-}ch}_2(E_*)=0$, then the underlying
holomorphic bundle $E$ admits a flat logarithmic connection with
unitary monodromy on the complement. Its residues preserve the
flags and act by $\lambda$ on the graded piece of weight $\lambda$.
\end{quote}

In particular the connection is logarithmic on the given bundle.
In our convention, a flat eigenvector $v$ with monodromy
$e^{2\pi\ii\lambda}$ gives the single-valued frame vector
$z^{-\lambda}v$. It has norm of order $|z|^{-\lambda}$ and
connection form $-\lambda\,\mathrm dz/z$. The prescribed range of
the weights fixes the choice of exponent. At a crossing one uses
simultaneous eigenvectors of the two commuting unitary monodromies.

\begin{proof}[Proof of Theorem~\ref{deformation}\textup{(i)}]
For $0<s<1$ all the weights in the table lie in $(0,1)$.
By Lemma~\ref{interpolation} the correspondence applies to
$\mathcal E_s$. By Lemma~\ref{fixedres} the resulting connection
is the pullback of $\widehat D_s$. Removing the unitary character
gives the assertion for $D_s$.
\end{proof}

\Needspace{11\baselineskip}
\begin{cor}\label{unitary}
At every intersection point $p$ and for every $0<s<1$ the connection
\begin{equation}\label{transverse}
       \mathrm d-\frac{s}{d}\sum_{i:\,p\in L_i}
                  P_i|_{W_p}\,\mathrm d\log(\ell_i|_{W_p})
\end{equation}
on the complement of the pencil in $W_p$ preserves a positive
definite Hermitian form.
\end{cor}
\begin{proof}
This is the quotient connection of $D_s$ on $V/U_p\simeq W_p$.
The weights of $D_s$ at irreducible intersections are $s/d$ at
the planes $H_i$, $n_p s/(2d)$ at the one-dimensional subspaces
$U_p$ with $n_p\ge3$, and $s$ at the origin. All lie in $(0,1)$. Thus \cite[Lemma~5.21]{DPcone} applies.
\end{proof}

\subsection{From unitarity to spherical metrics}\label{sphere}
We now prove Theorem~\ref{deformation}\textup{(ii)}. For the proof of
Theorem~\ref{main} the only result needed from the rest of this section
is Lemma~\ref{simplezero} on $\PP^1$, used in Section~\ref{firstzero}.

For $0<s<1$
let $K_s$ be a positive parallel Hermitian form for $D_s$. Write
$E(v)=v$ and $\epsilon=1-s$. Since
$P_i v\,\mathrm d\log\ell_i(\xi)=P_i\xi$, we have
\begin{equation}\label{psieuler}
                         D_s E=\epsilon I .
\end{equation}
In a local parallel unitary frame, $E$ therefore gives a holomorphic
map with invertible differential. Its projectivisation is locally constant
along the fibres of $V^\circ\to M$ and gives a local biholomorphism
from $M$ to $\PP^2$.
Changes of frame are unitary, so the pullbacks of the Fubini--Study
metric agree. Divide this metric by $\epsilon$ to obtain $g_s$ of
holomorphic sectional curvature $4\epsilon$.

Put $r_s=K_s(E,E)$. For $\xi$ tangent to $V^\circ$ at $v$ let
$\bar\xi$ denote its image in $T_{[v]}M$. By \eqref{psieuler} the Fubini--Study formula gives
\begin{equation}\label{linkmetric}
 g_s(\bar\xi,\bar\xi)=\frac{\epsilon}{r_s}
 \left(K_s(\xi,\xi)-\frac{|K_s(E,\xi)|^2}{r_s}\right).
\end{equation}
This is the rescaled metric on the complex link of the polyhedral
K\"ahler cone of $D_s$, whose Euler field is $E/\epsilon$
\cite[Theorem~1.1, (5.4), (5.7) and Lemma~7.30]{DPcone}.
Along a smooth part of $L_i$ the transverse cone angle is
$2\pi(1-s/d)$, and the complex link has the same angle
\cite[Corollary~1.3 and Lemma~7.48]{DPcone}.

\step{Dependence on $s$.}
Normalise $K_s$ to have trace one at a base point, using the
inner product in \eqref{balanceglobal}. It is unique by
\cite[Corollary~1.5]{DPcone}. The monodromy invariance equations
for finitely many generators together with the trace condition
form a linear system with real analytic coefficients. The solution
is unique even among Hermitian forms, since a small perturbation
of a positive form is positive. Solving by minors expresses the
entries as quotients of real analytic functions of one variable.
At either endpoint the entries are bounded, so any singularities
are removable. Parallel transport gives real analytic dependence
at every point of $V^\circ$.

At zero, differentiating the invariance equations for meridians
$M_i(s)=I+2\pi\ii(s/d)P_i+O(s^2)$ shows that $K_0$ commutes with
each $P_i$. Thus $K_0$ is scalar by irreducibility. Formula
\eqref{linkmetric} gives the chosen Fubini--Study metric at $s=0$.

\Needspace{25\baselineskip}
\subsection{The flat limit}\label{flatlimit}
At $s=1$ the Euler field is parallel by \eqref{psieuler} and
$\ker K_1(v)=\C v$ by \cite[Proposition~3.4]{CHL}, since the
weights are positive and the exponent at the origin is one.
We have $D_1=\widehat D_1$. The form $K_1$ is invariant under
dilations by the radial equation, so both descend to the middle
term of \eqref{EulerSeq}. They induce
a flat connection and a positive parallel metric $g_*$ on the
quotient $T\PP(V)$ over $M$. The
residue on $L_i$ is induced by $P_i/d$ on $V/\C v$, with
kernel $TL_i$ and trace $1/d$. The quotient connection is
torsion-free by \cite[Corollary~5.16 and Lemma~5.18]{DPn}.
Hence $g_*$ is polyhedral K\"ahler by \cite[Theorem~2.25]{DPn},
so is $g_{\rm PK}$ up to scale by Theorem~\ref{flatPK}.

We claim that $r_s$ has a simple zero at $s=1$. A higher order
zero would give an Euler field on the projective complement itself.
We include the case of the projective line for use in
Section~\ref{firstzero}.

\begin{lemma}\label{simplezero}
Let $D_s=\mathrm d-s\Omega$ be flat and torsion-free on the
complement of a central arrangement in $\C^2$ or $\C^3$, with
$D_s E=(1-s)I$. Let $K_s$ be a real analytic family of parallel
Hermitian forms, positive for $s<1$ near $1$, with
$\ker K_1=\C E$. Suppose the quotient at $s=1$ gives the flat
metric above, or a flat cone metric on $\PP^1$ with at least
three marked points and angles in $(0,2\pi)$. Then
\[
                  K_s(E,E)=c(1-s)+O((1-s)^2)
                  \qquad\text{with a constant }c>0 .
\]
\end{lemma}
\begin{proof}
Take Hermitian forms linear in the second variable. Put
\[
                 \alpha=\lim_{s\to1}\frac{K_s(E,\cdot)}{1-s}.
\]
For every real tangent vector $Y$ we have
$(D_s)_Y[K_s(E,\cdot)]=(1-s)K_s(Y,\cdot)$. Hence
\[
                   (D_1)_Y\alpha=K_1(Y,\cdot).
\]
In particular $c=\alpha(E)$ is constant and nonnegative. Under
$v\mapsto\lambda v$ the pullback of $K_s(E,\cdot)$ is
$|\lambda|^{2(1-s)}K_s(E,\cdot)$, since $\Omega(E)=I$ by
torsion-freeness and $D_s E=(1-s)I$. Thus
$\alpha$ is invariant under dilations.

Suppose $c=0$. Then $\alpha$ also annihilates the radial
direction, so descends to the projective complement. Let $\nabla$
be the induced flat connection there. Taking the metric dual of
the descended form gives a vector field $X$ satisfying
$\nabla_Y X=Y$ for every real tangent vector $Y$. Thus in flat coordinates $X$ is the position vector
plus a constant. Near a smooth point of a branch of angle
$2\pi\beta$ the flat coordinates are $(z^\beta,w)$, $0<\beta<1$
\cite[proof of Theorem~2.25]{DPn}. The meridian
rotates the first coordinate, so the constant in this direction
must vanish. In the original coordinates
\[
              X=\frac z\beta\,\partial_z+(w+C)\,\partial_w ,
\]
with the second term absent in dimension one. Thus $X$ extends
holomorphically and is tangent to the divisor.

On $\PP^1$ it vanishes at all the marked points, which is impossible for
a nonzero holomorphic vector field. On $\PP^2$ it extends across
the intersections by Hartogs' theorem. Tangency to all the lines
forces it to vanish at every intersection. Its restriction to
each line has $d+1\ge3$ zeros, so vanishes identically, contrary
to the displayed formula.
\end{proof}

Since $K_s(E,\cdot)=O(\epsilon)$, Lemma~\ref{simplezero} and
\eqref{linkmetric} give $g_s\to c^{-1}g_*$ smoothly on compact
subsets of $M$. This proves Theorem~\ref{deformation}\textup{(ii)}.

\endgroup
\Needspace{15\baselineskip}

\section{Pencils of lines and the round sphere}\label{pencils}
Let $W$ be a Hermitian plane. The lines through the origin in $W$
are the points of the projective line $\PP(W)$. We shall often
view $\PP(W)$ as the round unit sphere. Explicitly, if $P_a$ is
orthogonal projection onto the line represented by $a$, the map
\[
                  a\longmapsto A=\frac{2P_a-I_W}{\sqrt2}
\]
identifies $\PP(W)$ with the unit sphere in the three-dimensional
real space of traceless Hermitian operators on $W$, with the trace
inner product. Writing $d_{\rm FS}$ for Fubini--Study distance, we have
\[
             A\cdot B=2\tr(P_aP_b)-1=\cos(2d_{\rm FS}(a,b)).
\]
Thus spherical distance is twice Fubini--Study distance. In
particular, orthogonal lines correspond to antipodal points.
Projective unitary transformations act by rotations.

Write $D_m$ for a regular $m$-gon on a
great circle and $B_m$ for the union of $D_m$ with its two poles
($m\ge3$). In particular $B_4$ is the regular octahedron.
Write $C_m$ for a regular $m$-gon at height $-1/m$ together with the
north pole.

\paragraph{Admissible pencils.}
Let $\ell_1,\ldots,\ell_n$ be linear equations of distinct lines
in a Hermitian plane, $n\ge3$. Write $P_j$ for orthogonal projection
onto $(\ker\ell_j)^\perp$. The pencil is \emph{balanced} if
$\sum P_j=(n/2)I$. For such a pencil consider the family of flat Dunkl connections
\begin{equation}\label{pencilconn}
 \nabla_t=d-t\Omega,\qquad
 \Omega=\frac{2}{n}\sum_{j=1}^{n}P_j\,d\log\ell_j
\end{equation}
on the complement of the lines. Flatness follows from balance
by \cite[Proposition~2.3\textup{(i), (iv)}]{CHL}. We call the pencil \emph{admissible}
if it is balanced and, for all sufficiently small positive $t$,
the monodromy preserves a positive definite Hermitian form. This
form may depend on $t$.

In Sections~\ref{pencils}--\ref{recognition} the marked points on
the sphere represent the lines of the pencil. Their antipodes
represent the normal lines $(\ker\ell_j)^\perp$. Balance means that the corresponding
unit vectors on the sphere sum to zero.
For the relation with spherical metrics on the projective line see
\cite[Lemmas~A.6 and~A.7]{DP}.

For a pencil of $n\ge3$ lines through a point $p$ of a Hirzebruch arrangement,
take $W=W_p$ in \eqref{balanceglobal}. The second identity gives
balance of the pencil. The connection
\eqref{transverse} is precisely \eqref{pencilconn} with
\[
                              t=\frac{ns}{2d}.
\]
Thus Corollary~\ref{unitary} gives unitarity for $0<t<n/(2d)$.
For admissibility we only need this for small positive $t$, so
the degree estimate in Lemma~\ref{interpolation} suffices. At $s=1$
the metric is flat and $t=n/(2d)<1$, since $n\le d+1<2d$. To reach
the first value $t=1$ at which the invariant form degenerates,
we continue the forms beyond the interval supplied by the deformation.

\begin{theorem}[Local classification]\label{thm:list}
For $3\le n\le7$, the admissible pencils up to unitary equivalence
are the following configurations of $n$ points on the round sphere.
\begin{enumerate}[label=\textup{(\roman*)}]
\item A regular polygon on a great circle, with both poles or neither.
\item A regular $m$-gon at height $-1/m$ together with the north pole,
where $m=n-1$.

\end{enumerate}
\end{theorem}

In \textup{(i)} we allow a pair of opposite vertices when both poles
are present. With this convention $B_2=D_4$ is the square. In \textup{(ii)} the cases $m=2,3$
give an equilateral triangle and a tetrahedron. Each configuration
on the list is congruent to its antipodal configuration by a rotation.

We prove Theorem~\ref{thm:list} in Sections~\ref{equilibrium}
and~\ref{sec:neg}. We use only the necessity of the list in
the proof of Theorem~\ref{main}. For pencils of eight or more
lines the geometric argument in Sections~\ref{normals}--\ref{phases}
requires only balance.

\Needspace{19\baselineskip}
\section{The kernel foliation and logarithmic equilibrium on the sphere}\label{equilibrium}
Fix an admissible pencil of $n\ge3$ lines in $\C^2$, with no upper
bound on $n$. Write $F=\prod_i\ell_i$ and let $q_i$ be the point of
the unit sphere corresponding to $\ker\ell_i$. We say that the points
are in \emph{logarithmic equilibrium} if the configuration is a critical
point of
\[
                       \sum_{i<j}\log(1-q_i\cdot q_j)
\]
on the space of configurations of distinct points on the unit sphere.

\begin{prop}\label{fekete}
The connections $\nabla_t$ of \eqref{pencilconn} admit a real analytic
family of nonzero parallel Hermitian forms $K_t$, $t\in\R$, positive
definite for $0\le t<1$. The first two positive values of $t$ at which
$K_t$ has rank one are $1$ and $n-1$. The corresponding kernel
foliations are the radial foliation and the foliation $F=\mathrm{const}$,
respectively. In particular, the points $q_1,\ldots,q_n$ are in
logarithmic equilibrium.
\end{prop}

For four real lines, the calculation in the introduction now shows
that the four points form a square.

By \cite[Proposition~2.3]{DP}, the balanced metric on a pencil
of $n\ge3$ lines is unique up to scale. Pulling back the target
metric, we see that any projectivity between balanced pencils is
induced by a unitary map.

\subsection{The first integral of a parallel foliation}\label{firstintegral}
The kernel of a parallel Hermitian form of rank one on the complement
of the pencil is a parallel holomorphic line field. We call the
resulting foliation the \emph{kernel foliation}. Conversely, a
monodromy-invariant line determines a parallel line field. Choose a
nonzero parallel covector $\alpha$ annihilating this field on the
universal cover. Its continuation along every loop multiplies it by a
scalar of absolute value one. Indeed this holds for meridians by
the real residue eigenvalues, and meridians generate the fundamental
group. Thus $\alpha^*\alpha$ descends to a parallel Hermitian form of
rank one with the prescribed kernel.

Let $E(v)=v$ be the Euler field. Since $\Omega(\xi)v=\xi$ by balance,
\[
        \nabla_t E=(1-t)I,\qquad
        u=\alpha(E),\qquad du=(1-t)\alpha .
\]
At $t=1$ the field $E$ is parallel. For $t\ne1$ we have a first
integral $u$ of the foliation. It is homogeneous of degree $1-t$
since $du(E)=(1-t)u$. In particular, knowing this one function
recovers the parallel line field. We use the relation between parallel
line fields and homogeneous forms studied in \cite[Proposition~2.2 and Lemma~3.2]{CHL}.

\subsection{The scalar equation and a degree count}\label{degcount}
Choose an orthonormal basis of $\C^2$ and use the affine chart
$z\mapsto[1:z]$ on $\PP^1$. We call such a chart \emph{unitary}.
Write $p_j$ for the slopes of the lines in this chart and $F(z)$ for
$F(1,z)$. Along the section $z\mapsto(1,z)^{\mathsf T}$ the Euler
field is $E=(1,z)^{\mathsf T}$.
Up to a constant factor in $F$ we have
\[
 F(z)=\prod_{p_j\ne\infty}(z-p_j),\qquad S=\frac{F'}{nF},\qquad
 h=-\frac2n\sum_{p_j\ne\infty}
 \frac{\overline{p_j}}{(1+|p_j|^2)(z-p_j)} .
\]
Removing half the trace from $\Omega$ changes the monodromy only by
a unitary character for real $t$. By balance the resulting form
$\Omega_0$ vanishes on the radial vector field. It is homogeneous
of degree zero and hence descends to the punctured projective line.
In the frame $E,E'$ its matrix as an endomorphism-valued form is
\[
 \Omega_0=\begin{pmatrix}-S&h\\1&S\end{pmatrix}dz.
\]
Indeed, $P_j E=(z-p_j)P_j E'$ for each finite slope and $P_\infty E'=0$
if one slope is infinite. Thus $\Omega_0 E=(E'-SE)dz$, and the first
component of $\Omega_0 E'$ gives $h$.

Since
$\Omega(E')E'=hE+2SE'$, differentiating $u'=(1-t)\alpha(E')$
and using $d\alpha=-t\alpha\Omega$ gives
\begin{equation}\label{firstode}
                 u''+2tSu'+t(1-t)hu=0 .
\end{equation}
Removing the first derivative by setting $f=F^{t/n}u$ gives
\begin{equation}\label{scalar}
 f''=Q_t f,\qquad Q_t=tS'+t^2S^2-t(1-t)h .
\end{equation}
The factor makes $f$ homogeneous of degree one. Under inversion,
for example, $\widetilde f(\zeta)=\zeta f(1/\zeta)$.

For clarity we describe the correspondence of the two monodromies.
Take two independent parallel covectors as the rows of a matrix
$A$. The matrix $Z=F^{t/n}A$ satisfies $dZ=-tZ\Omega_0$.
Normalise $Z(z_0)=I$ at an ordinary point. The two entries of $ZE$
solve \eqref{scalar} and their Wronskian is $(1-t)\det Z=1-t$,
since $(ZE)'=tSZE+(1-t)ZE'$. Thus for $t\ne1$ every scalar
solution comes from a parallel covector, and the change from $A$ to
$Z$ only twists the monodromy by a unitary character. At $t=1$
the two entries cease to be a basis. The equation itself and its
coordinate transformation law still hold by continuity.

\step{The degree of a first integral.}
A single degree count restricts the values of $t$, both positive
and negative, for which the monodromy can preserve a line.
Suppose $t\ne1$ and the monodromy
of $\nabla_t$ preserves a line in the fibre at the base point.
Choose a covector spanning its annihilator and extend it by parallel
transport to a covector $\alpha$ on the universal cover. Around a
positive meridian $\alpha$ is multiplied by $1$ or
$e^{-4\pi\ii t/n}$, the eigenvalues of the dual monodromy. The
first integral $u=\alpha(E)$ changes by the same scalar.

Put $\gamma=1-2t/n$.
At each puncture the exponents of \eqref{firstode} are $0$ and
$\gamma$. Indeed, in a unitary chart in which the puncture is finite,
$S$ has residue $1/n$ and $h$ has at most a simple pole.
A logarithmic term would add a nonzero multiple of an independent
solution upon continuation. As $u$ changes only by a scalar, its
Frobenius expansion has no logarithm, even when the exponents
differ by an integer \cite[\S2.7\textup{(i)}]{DLMF}.
The leading exponent must be a root of the indicial equation.
In particular, if $\gamma$ is a nonzero integer and $u$ is a sum
of two Frobenius solutions without logarithmic terms, one for
each exponent, the smaller exponent gives the leading term.
Thus near a nonzero point of each line, $u$ is a holomorphic unit
times either $1$ or $\ell_i^\gamma$.

Let $J$ consist of the lines of the second kind, taking $J$ empty
if $\gamma=0$. Put $H=\prod_{i\in J}\ell_i$ and $j=|J|$.
The function $P=H^{-\gamma}u$ has trivial monodromy on meridians,
so is single-valued. It extends holomorphically across the
punctured lines, and then over the origin by Hartogs' theorem.
It is consequently a homogeneous polynomial of some degree $p\ge0$.
Its zeros are simple by uniqueness for \eqref{firstode} at ordinary
points, and none coincides with a puncture. Comparing degrees gives
\[
       u=H^{1-2t/n}P,\qquad
       1-t=j(1-2t/n)+p .
\]
For $0<t<1$ this is impossible, since $1-2t/n>1-t$ and $1-t$ is
not an integer. For $t>1$ we have $j\ge1$ and
$t(2j-n)=n(j+p-1)\ge0$. Equality would force $j=1$, $p=0$ and
$n=2$. Thus $2j>n$ and
\[
       (2j-n)(t-n+1)=(n-2)(n-j)+np\ge0 .
\]
Thus the monodromy is irreducible on both $(0,1)$ and $(1,n-1)$.
At $t=n-1$ an invariant line forces $j=n$ and $p=0$, so up to a
constant $u=F^{(2-n)/n}$. It remains to show that such a line exists.

\subsection{Continuation of the invariant forms}
We use the continuation argument of
\cite[Corollary~5.3 and Remark~5.4]{DP} to choose the invariant
forms analytically.

\begin{lemma}\label{continuation}
The connections $\nabla_t$ admit a real analytic family of nonzero
parallel Hermitian forms $K_t$, $t\in\R$, with $K_0$ the given
Hermitian metric.
\end{lemma}
\begin{proof}
Fix a base point. For a generating system of meridians the
monodromy matrices $M_j(t)$ are analytic and
$M_j(t)=I+4\pi\ii t P_j/n+O(t^2)$ by integration.
On the four-dimensional real space of Hermitian matrices the system
\[
               (M_j(t)^* K M_j(t)-K)/t=0
\]
extends analytically to $t=0$, where it says that $K$ commutes
with every $P_j$. Such a matrix is scalar since it has at least
three eigenlines. Thus the system has rank three at zero.
For all sufficiently small positive $t$, admissibility gives a
nonzero solution. Every $4\times4$ minor vanishes on this interval
and hence, by real analyticity, on the whole real axis. Thus the
rank is everywhere at most three.

Take the signed $3\times3$ minors of three rows independent at zero. They form an analytic solution, nonzero
except at isolated points. Normalise it to constant length, choosing
the sign on successive intervals to extend analytically across each
zero. This is possible by factoring out the common order of vanishing.
Choose the normalisation giving $I$ at zero and extend by parallel
transport.
\end{proof}

\subsection{The first degeneration of the Hermitian form}\label{firstzero}
The pencil is irreducible since $n\ge3$. Its weights $\kappa_j=2/n$
give $\kappa_0=1$ in the notation of \cite{CHL}. Hence
\cite[Theorem~3.1\textup{(i), (ii)}]{CHL} applies to the family
$K_t$. It is positive definite for $0\le t<1$, and the kernel of
$K_1$ is spanned by the Euler field. Thus for every pencil the
first kernel foliation is radial.

In the frame $E,E'$ at $t=1$ the first vector is parallel.
Taking the trace gives the connection form $-(2/n)\,d\log F$ on
the quotient. Thus $K_1$ induces the flat metric
$C|F|^{-4/n}|dz|^2$ with angle $2\pi(1-2/n)$ at each of the $n$
marked points. Since $\nabla_t E=(1-t)I$, Lemma~\ref{simplezero} gives
\[
           K_t(E,E)=c(1-t)+O((1-t)^2),\qquad c>0 .
\]

\subsection{Between the two degenerations}
By the degree count in Section~\ref{degcount}, $K_t$ is
nonsingular for $1<t<n-1$, since otherwise its kernel would be
an invariant line. Just above $t=1$ it is negative on $E$ at the
base point, while the positive eigenvalue of $K_1$ persists.
Thus its signature is $(1,1)$ throughout the interval.

Normalise $F(1,z_0)=1$ at the base point, and use the solution column
$f=ZE$ of \eqref{scalar} above. Write
\[
 H_t=-K_t(z_0),\qquad
 \rho_t=f^*H_t f=-|F|^{2t/n}K_t(E,E).
\]
Here the last equality follows from $Z=F^{t/n}A$ and parallel
transport. The sign of $\rho_t$ is independent of the chart.

For $1<t\le n/2$ the sign below is also asserted in
\cite[Theorem~3.1\textup{(iii)}]{CHL}. We give an independent
argument on the whole interval.

\begin{lemma}\label{positive}
For $1<t<n-1$, $\rho_t$ is positive at every ordinary point.
If $H_{n-1}$ is nonsingular the same holds at $n-1$.
\end{lemma}
\begin{proof}
Let $I=[1,n-1]$ if $H_{n-1}$ is nonsingular and $I=[1,n-1)$
otherwise. To include $t=1$ we divide out the zero there. Put
\[
 R_t=\frac{\rho_t}{t-1}\quad(t>1),\qquad R_1=c|F|^{2/n}.
\]
The expansion of $K_t(E,E)$ at $1$ shows that $R_t$ depends
continuously on $t$, with all spatial derivatives on compact sets
away from the punctures. We shall show that
\[
       I_+=\{t\in I:R_t>0\text{ at every ordinary point}\}
\]
is both open and closed in $I$. It contains $1$ since $c>0$.

\step{Closedness.}
At a limit point $t>1$ of $I_+$ we have $\rho_t\ge0$.
If $\rho_t$ vanished at an ordinary point, its derivative would
also vanish there. Thus $f^*H_t f=f^*H_t f'=0$. This is impossible
since $f,f'$ are independent and $H_t$ is nonsingular.

\step{A disc of radius independent of $t$ at each puncture.}
For openness it suffices to control the sign near the punctures,
by compactness of the complement of small discs about them.
Take a coordinate $x$ centred at a puncture. The exponents of
\eqref{scalar} are $t/n$ and $1-t/n$. Put $\beta=|2t/n-1|$, so
$0\le\beta\le1-2/n$. The two Frobenius series
\[
        v_\pm=x^{(1\pm\beta)/2}G_\pm(x),\qquad G_\pm(0)=1,
\]
coincide when $\beta=0$. We need their holomorphic factors to
depend continuously on $t$ on a fixed disc, even at that value.

Write $x^2Q_t=(\beta^2-1)/4+\sum_{j\ge1}q_jx^j$. The coefficients
of $G_\pm$ satisfy
\[
      i(i\pm\beta)G_{\pm,i}=\sum_{j=1}^i q_jG_{\pm,i-j}.
\]
For $i\ge1$ we have $i(i\pm\beta)\ge2/n$. Since $Q_t$
is polynomial in $t$ with fixed poles, we can choose $r_0>0$ so
that $\sum_{j\ge1}|q_j|r_0^j<2/n$ uniformly for $1\le t\le n-1$.
Induction gives $|G_{\pm,i}|r_0^i\le1$. On a smaller closed disc
the series and their derivatives converge uniformly and neither
factor vanishes.

\step{Openness at $1$.}
Write $u_t=R_t/|v_-|^2$. For $t>1$ and $\beta>0$ the two local
monodromy eigenvalues are distinct and have modulus one. In the
basis $v_-,v_+$ the invariant form is therefore diagonal. Since
it has signature $(1,1)$,
\[
               u_t=A+B|v_+/v_-|^2,\qquad AB<0 .
\]
At $t=1$ the solution $F^{1/n}$ is proportional to $v_-$, so
$u_1$ is a positive constant. Choose two ordinary points of the
disc where $|v_+/v_-|$ has different values at $1$. Evaluating
the displayed identity there gives two linear equations for
$A,B$ whose determinant stays away from zero near $1$. Hence
$A\to u_1$ and $B\to0$. As $|v_+/v_-|=|x|^\beta|G_+/G_-|$ is
uniformly bounded, positivity persists on the punctured disc.

\step{Openness at $t>1$.}
We use a sign that persists when the exponents coincide. For
$t\in I_+$ with $t>1$ we claim that the circular mean of $u_t$
has strictly negative radial derivative. If $\beta>0$, letting
$x\to0$ gives $A>0$ and hence $B<0$. Writing
$G_+/G_-=\sum_{j\ge0}a_jx^j$, the circular mean is
\[
                  A+B\sum_{j\ge0}|a_j|^2r^{2j+2\beta},
                  \qquad r=|x|.
\]
This proves the claim since $a_0=1$.

At $\beta=0$ a second solution is $v_-w$ with $w'=v_-^{-2}$.
Thus $w=\log x$ plus a holomorphic function. Invariance under
$w\mapsto w+2\pi\ii$ gives $u_t=2C\Re w+D$ with $C,D$ real.
Nonsingularity gives $C\ne0$ and positivity near zero forces $C<0$.
The radial derivative of the mean is $2C/r<0$.

Fix $t_0\in I_+$ with $t_0>1$. Take a neighbourhood of $t_0$
that excludes $n/2$ unless $t_0=n/2$. On a fixed small circle,
positivity and the strict derivative inequality persist for $t$
close to $t_0$. For $t\ne t_0$ in this neighbourhood we have
$\beta>0$, so the formula for the mean forces $B<0$. The function
$u_t$ is then superharmonic on the punctured disc and extends
continuously across zero with value $A$. The minimum principle
gives positivity on the whole disc. This proves openness and
hence $I_+=I$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{fekete}]
Suppose $H_{n-1}$ is nonsingular. It has signature $(1,1)$
by continuity. By Lemma~\ref{positive}, $[f]$ takes values in the
disc of positive lines for $H_{n-1}$. Its Wronskian $2-n$ is
nonzero. Pulling back the hyperbolic metric therefore gives a
metric on the punctured projective line, single-valued by monodromy
invariance. At each puncture the smaller exponent corresponds to a
positive line, since $A>0$ in the proof of the lemma. In a disc
coordinate centred at that line, the developing map is
$x^{1-2/n}$ times a holomorphic unit. Thus the metric has finite
area and cone angle $2\pi(1-2/n)$ at each puncture.
The conical Gauss--Bonnet formula
\cite[\S2, Proposition~1]{Troyanov} gives total curvature
$2\pi(2-n\cdot 2/n)=0$, contradicting negative curvature.

\step{The kernel at the second degeneration.}
Consequently $K_{n-1}$ has rank one. Its kernel is a parallel
line field, so by the equality case of the degree count in
Section~\ref{degcount} its first integral is
\[
                      u=F^{(2-n)/n}
\]
up to a constant. The leaves are the connected components of the
level sets of $F$ on the complement of the pencil.

\step{From the foliation to equilibrium.}
The differential of this first integral is parallel. In
\eqref{firstode} substitute $u'/u=(2-n)S$ and $t=n-1$. We obtain
\[
                 S'+nS^2+(n-1)h=0 .
\]
Place one of the marked points at zero by a unitary change of coordinates. The
function $h$ is regular there and $S'$ has zero residue, so $S^2$
has zero residue. Equivalently
\[
                         \sum_{p_j\ne0,\infty}1/p_j=0 .
\]
This is the equilibrium equation at the chosen point,
since in these coordinates $1-q(z)\cdot q(p)$ equals
$2|z-p|^2/((1+|z|^2)(1+|p|^2))$. Differentiate the logarithm at
$z=0$ and sum over the other points. We can place any of the points at zero.
\end{proof}

\subsection{Equilibrium and the symmetry \texorpdfstring{$t\mapsto n-t$}{t to n-t}}\label{symmetry}
The chordal distance formula used above gives, at every finite
zero $p$ of $F$ in a unitary chart,
\begin{equation}\label{eq:equilibrium}
 \frac{F''(p)}{2F'(p)}
  =\sum_{p_j\ne p,\infty}\frac1{p-p_j}
  =(n-1)\frac{\bar p}{1+|p|^2}.
\end{equation}
In any projective coordinate the last fraction is replaced by
$\partial_z\log\|(1,z)\|^2|_{z=p}$. Indeed $1-q_i\cdot q_j$ is twice
the squared norm of the exterior product of lifts of the two points
divided by the product of their squared norms. Differentiating its
logarithm gives the assertion, also when one of the other points
is at infinity. For a zero of $F$ at infinity use the reciprocal coordinate.

The symmetry $t\mapsto n-t$ interchanges $1$ and $n-1$, the first
two positive values of $t$ for which $K_t$ degenerates. To see where
this symmetry comes from, consider an arbitrary balanced pencil.
In a unitary chart
in which all slopes are finite, put
\[
      \mathcal D=S'+nS^2+(n-1)h,\qquad
      Q=-\frac{S'+S^2}{n-1}.
\]
The double poles of $\mathcal D$ cancel. At a zero $p$ of $F$ its residue is
\[
       \frac2n\left(\frac{F''(p)}{2F'(p)}
                      -(n-1)\frac{\bar p}{1+|p|^2}\right).
\]
Since $\mathcal D$ tends to zero at infinity, equilibrium is
equivalent to $\mathcal D=0$. Regrouping the terms in
\eqref{scalar} gives
\[
                Q_t=t(t-n)Q+\frac{t(t-1)}{n-1}\mathcal D .
\]
Thus the scalar equation is invariant under $t\mapsto n-t$
exactly when the points on the sphere are in equilibrium.

For our admissible pencil we have proved equilibrium. Consequently
\begin{equation}\label{eq:equal}
 f''=t(t-n)Q f,\qquad
 Q=\frac{(n-1)F'^2-nFF''}{n^2(n-1)F^2}.
\end{equation}
At $t=1$ the Euler field is parallel, so $F^{1/n}$ solves the
scalar equation. The same solution at $t=n-1$ gives
$u=F^{-(n-1)/n}F^{1/n}=F^{(2-n)/n}$, the first integral found
above. Thus the symmetry, once established, recovers the
first integral at the second degeneration from the Euler field.

The expression $Q\,dz^2$ is a quadratic differential, as one
checks by a fractional linear change of coordinate. Thus
\eqref{eq:equal} holds in every projective coordinate, with $f$
transforming as a linear form and $F$ as a form of degree $n$.
For the first integral the corresponding equation is
\[
             Fu''+\frac{2t}{n}F'u'
                    +\frac{t(t-1)}{n(n-1)}F''u=0 ,
\]
obtained by setting $f=F^{t/n}u$. Suppose $t\ne1$ and $u$ is a
nonzero solution such that continuation around each loop multiplies
$u$ by a scalar. Then $u$ determines a parallel line field by
Section~\ref{degcount}. We shall apply this when $t<0$.

\section{A parallel foliation for some \texorpdfstring{$t<0$}{t < 0}}\label{sec:neg}
As $t$ decreases from zero we again find a parallel foliation.
This time we study how its leaves meet the individual lines of
the pencil. Write $t=-s$, with $s>0$.

\begin{prop}\label{negfoliation}
For some $0<s\le\lfloor n/2\rfloor$ the connection $\nabla_{-s}$
admits a parallel foliation on the complement of the pencil. It
extends across the punctured lines and is tangent to a homogeneous
polynomial vector field of degree $k\ge1$ with no zeros off the
origin. Along each line it is either tangent or orthogonal to that
line. If $j$ of the lines are tangent, then $k+j\le\lfloor n/2\rfloor$.
\end{prop}

For nonintegral residue traces, the extension of an invariant
foliation, the two possible directions along each line and the
degree formula below follow from \cite[Lemmas~3.12--3.16]{DP}. Our proof
uses the first integral to include the case $s=n/2$, when the
residue traces are $-1$.

It suffices to find a value of $s$ for which the monodromy preserves
a line. As explained in Section~\ref{firstintegral}, this gives a
parallel Hermitian form of rank one.
We do not require the particular form $K_{-s}$ obtained by
continuation to have rank one.

\begin{lemma}\label{reducible}
For some $0<s\le\lfloor n/2\rfloor$ the monodromy of
\eqref{eq:equal} at $t=-s$ preserves a complex line.
\end{lemma}
\begin{proof}
Suppose it is irreducible throughout this range. The form $K_{-s}$ of
Lemma~\ref{continuation} is positive at zero and remains positive
definite, since the kernel of a degenerate form would be invariant.
At $s=\lfloor n/2\rfloor$ we can therefore take the monodromy in
$\mathrm{SU}(2)$.

Choose standard meridians around the $n$ punctures of the
projective line. Their monodromy matrices satisfy $M_1\cdots M_n=I$.
Indeed, by Section~\ref{degcount} the form $\Omega_0$ descends to
the projective line and is regular away from the punctures. The system
$dZ=-tZ\Omega_0$ gives the monodromy of \eqref{eq:equal}, since
the entries of $ZE$ form a basis for $t=-s$. The product of the
meridians is contractible, giving the identity in $\mathrm{SL}(2,\C)$.

The meridians have eigenvalues
$\exp(\pm2\pi\ii s/n)$ by the exponents of \eqref{eq:equal}.
For even $n$ each meridian would equal $-I$, a contradiction.

For odd $n$ we use the equality case of the polygon inequality
in $\mathrm{SU}(2)$ \cite[Corollary~2.25\textup{(I)}]{MP}.
Here it has a short geometric proof. Put $V_i=-M_i$. Since
$s=(n-1)/2$, the eigenvalues of $V_i$ are $e^{\pm\pi\ii/n}$.
On the unit three-sphere $\mathrm{SU}(2)$ the successive points
\[
             I,\quad V_1,\quad V_1V_2,\quad\ldots,\quad
             V_1\cdots V_n=-I
\]
have consecutive distances $\pi/n$. Joining consecutive
points by shortest arcs gives a path of length $\pi$ between
antipodes. It is therefore a great semicircle. The great circle
through it is a one-parameter subgroup, so all the partial
products and hence all $V_i$ lie in that subgroup. The $M_i$
commute and have a common eigenline, again a contradiction.
\end{proof}

\subsection{How the foliation meets the pencil}\label{sec:meets}
\begin{proof}[Proof of Proposition~\ref{negfoliation}]
Take $s$ as in Lemma~\ref{reducible} and put $\tau=s/n$.
By Section~\ref{degcount} the invariant line gives a first
integral $U$ with
\[
               U=H^{1+2\tau}P,\qquad
               1+s=j(1+2\tau)+p .
\]
Here $H$ is the product of the $j$ equations indexed by $J$,
and $P$ is a form of degree $p$ with simple zeros disjoint from
the zeros of $F$. The covector $dU$ is parallel. We now identify the
geometric meaning of $J$.

\step{Lines orthogonal to the foliation.}
For $i\notin J$, $U$ is holomorphic and nonzero
along the line. By homogeneity $dU$ does not vanish there. Write
$\alpha=dU$ as a row of coefficients. Taking the residue in its
parallel transport equation
\[
                          d\alpha=s\alpha\Omega
\]
gives $\alpha P_i=0$ on the line. Thus the normal to the line
is tangent to the leaf.

\step{Lines tangent to the foliation.}
For $i\in J$ we have $U=\ell_i^{1+2\tau}b$ with
$b$ a holomorphic unit. The form
\[
            \ell_i^{-2\tau}dU=(1+2\tau)b\,d\ell_i+\ell_i\,db
\]
extends across the line and has the line itself as kernel there.

\step{The degree.}
Thus $J$ indexes precisely the lines tangent to the foliation. The common
multivalued factor cancels in
\begin{equation}\label{GU}
 G=H^{-2\tau}U=HP,\qquad
 W=H^{-2\tau}dU=H\,dP+(1+2\tau)P\,dH .
\end{equation}
The form $W=W_1\,dx+W_2\,dy$ is nowhere zero off the origin,
by parallelism away from the pencil and the local calculations
along it. Its coefficients are homogeneous polynomials of degree
\[
                k=j+p-1=s-2\tau j .
\]
A nonzero constant vector field can be tangent to at most one line
of the pencil and orthogonal to at most one other. Hence $k\ge1$,
so $j<n/2$ and
\begin{equation}\label{degreebounds}
 k\ge1,\qquad \tau=\frac{k}{n-2j},\qquad
 k+j=s+j(1-2s/n)\le\lfloor n/2\rfloor .
\end{equation}
Indeed, $n/2-(k+j)=(n/2-s)(1-2j/n)\ge0$, and $k+j$ is integral.
The required vector field is
\[
                    V=\frac1{s+1}(-W_2,W_1).
\]
\end{proof}

Euler's formula gives
\[
               \det(E,V)=\frac{W(E)}{s+1}=G .
\]
Thus the $k+1$ distinct zeros of $G=HP$ are precisely the
directions in which the foliation is radial. In particular $j\le k+1$.
The foliation even has a polynomial first integral. If $2\tau=a/b$
with $a,b$ positive integers, then $U^b=H^{a+b}P^b$.

At $s=n/2$ the exponents of \eqref{eq:equal} at each puncture are
$-1/2$ and $3/2$. At a puncture indexed by $i\notin J$, $U$ is
holomorphic and nonzero, so $F^{-\tau}U$ is a Frobenius solution
of exponent $-1/2$ without a logarithmic term. Frobenius theory
always gives a solution of the larger exponent $3/2$ without a
logarithmic term. Thus the local monodromy is $-I$. If $j\le1$,
the product relation gives $-I$ also at the remaining puncture,
if any, since $n$ is even. We shall use this observation for four
and six lines in Section~\ref{sec:end}.

\subsection{The differential equation and the polar map}
We now use the two foliations together. The foliation at $n-1$
gave equilibrium. The equation at the end of Section~\ref{symmetry}
therefore applies to the first integral $U$ at $t=-s$ and gives
\begin{equation}\label{eq:negODE}
    FU''-2\tau F'U'+\mu F''U=0,\qquad
    \mu=\frac{s(s+1)}{n(n-1)} .
\end{equation}
This substitution works for any local solution. The forms $F,U$
are homogeneous of degrees $n,s+1$, with $U$ possibly multivalued.
In coordinates $(x,y)=(1,z)$ the left hand side is the second
transvectant
\[
 \frac{F_{xx}U_{yy}-2F_{xy}U_{xy}+F_{yy}U_{xx}}{n(n-1)}.
\]
In particular its vanishing is invariant under projectivities.
This can also be seen directly by the chain rule.

The second equation expresses orthogonality. If $p$ represents a line
orthogonal to the foliation, then $W$ at $p$ is proportional to the Hermitian dual
of $(1,p)$. By homogeneity
its components are proportional to $((s+1)U(p)-pU'(p),U'(p))$.
In a chart with
$\|(1,z)\|^2=1+hz+\bar h\bar z+c|z|^2$, $c>|h|^2$, we obtain
\begin{equation}\label{eq:negpolar}
 N_U(p):=\frac{U'(p)}{(s+1)U(p)-pU'(p)}
             =\frac{h+c\bar p}{1+\bar h\bar p}.
\end{equation}
The equality is projective, so it includes infinite values.
The \emph{polar map} $N_U=[W_1:W_2]$ has degree $k$ since
$W_1,W_2$ are forms of degree $k$ with no common projective zero.

For $k\ge2$ we deduce
\begin{equation}\label{eq:negcount}
                          n-j\le k^2+1 .
\end{equation}
Choose a chart in which all slopes are finite. The rational function
$R=(N_U-h)/(c-\bar h N_U)$ has degree $k$ and satisfies
$R(p)=\bar p$ at the $n-j$ points indexed by $i\notin J$. If $\bar R$ denotes the map
obtained by conjugating the coefficients, each of these points is
fixed by $\bar R\circ R$. This map has degree $k^2>1$, so it has
at most $k^2+1$ fixed points. The sharper general bound $5k-5$
of \cite[Theorem~1]{KN} agrees with \eqref{eq:negcount} for
$k=2,3$. For seven lines all orthogonal to the foliation,
we shall use the polar equation to invert the polar map on the
seven points.

\subsection{Linear vector fields}\label{lowdegrees}
For $k=1$ the vector field $V$ induces a projectivity of $\PP^1$,
since its components are linear and have no common projective zero.
Composing with the antipodal map gives an anti-M\"obius map.
It fixes the points representing lines orthogonal to the foliation
and sends those representing lines tangent to it to their antipodes. By \eqref{degreebounds} the number
of fixed points among the $n$ points is
$m=n-j\ge\lceil n/2\rceil+1\ge3$. Hence the map is reflection
in the circle through these $m$ points.
After a unitary change of coordinate this reflection is
$z\mapsto r^2/\bar z$ for $r>0$. Only the poles can be sent to
their antipodes.

Let $A$ be the monic polynomial whose roots are these $m$ points
on $|z|=r$. At every root $p$ the quantity $pA''(p)/(2A'(p))$ is real
by \eqref{eq:equilibrium}, since a possible pole at zero contributes
one after multiplication by $p$. Each summand $p/(p-q)$, $q\ne p$
on the same circle, has real part $1/2$. Thus $zA''-(m-1)A'$
vanishes at every root of $A$ and hence identically. These points form
a regular polygon, and balance determines its latitude.
For $j=0,1,2$ we get $D_n$, $C_{n-1}$ and $B_{n-2}$, respectively.
The last case requires $n\ge6$ by \eqref{degreebounds}. Thus for
five lines a linear vector field gives only $D_5$ or $C_4$. We shall
obtain $B_3$ from a quadratic vector field.

\subsection{Quadratic vector fields}\label{cases}
For $k=2$ the bounds \eqref{degreebounds} and \eqref{eq:negcount}
give $\lceil n/2\rceil+2\le n-j\le5$. The only cases are
$(n,j)=(4,0),(5,0),(6,1)$. In both even cases $s=n/2$ and the
local solutions have no logarithmic terms.

Section~\ref{sec:end} handles four and six lines. For five
lines we have $U=G$, a cubic with simple roots. Take a projective
coordinate in which $G=z^3-1$. Equation~\eqref{eq:negODE} becomes
\[
                  6GF''-16G'F'+20G''F=0 .
\]
The operator sends $z^i$ to
$6(i-4)(i-5)z^{i+1}-6i(i-1)z^{i-2}$. Comparing coefficients gives
$F$ proportional to $z^4+z$, with a fifth zero at infinity. These
points form $B_3$, by uniqueness of the balanced metric.

For comparison, the classification of logarithmic critical
configurations \cite[\S4.1, Tables~5 and~6]{Fekete} gives the
same lists for four and five points. For six points equilibrium
alone also allows two aligned triangles
\cite[\S4.2.1 and Table~11]{Fekete}.

For $3\le n\le7$ the only possibility with $k>2$ is $k=3$, $j=0$,
by the bound $k+j\le\lfloor n/2\rfloor$. Then $n=6$ or $7$.
We first treat the remaining cases for four and six lines together
and then exclude a cubic vector field for seven lines.

\subsection{Four and six lines at \texorpdfstring{$t=-n/2$}{t = -n/2}}\label{sec:end}
Suppose $n=4$ or $6$, $s=n/2$ and $j\le1$. This includes
$(n,k,j)=(4,2,0),(6,2,1),(6,3,0)$. By Section~\ref{sec:meets} the local
solutions at $t=-n/2$ have no logarithmic terms at any puncture.

Put $d=n/2+1$ and $\lambda=d/(2(2d-3))$. Multiplying a scalar
solution by $F^{1/2}$ gives a solution of
\begin{equation}\label{eq:endpoint}
                   FU''-F'U'+\lambda F''U=0
\end{equation}
by \eqref{eq:negODE}. The exponents are now $0,2$. Thus all
solutions extend holomorphically across each puncture in a local chart.
Since meridians generate the fundamental group, the monodromy is
trivial. In the chart at infinity the solution is represented by
$z^dU(1/z)$, by the covariance of \eqref{eq:negODE}. Hence we
have two independent global solutions which are binary forms of
degree $d$.

Choose a unitary chart centred at one of the marked points.
Logarithmic equilibrium gives
$F''(0)=0$, so \eqref{eq:endpoint} gives $U'(0)=0$ for every
solution. Choose a basis $P,Q$ with
\[
             P=1+O(z^3),\qquad Q=z^2+O(z^3).
\]
Indeed we can subtract a multiple of the solution of order two
to cancel the quadratic term of the other solution.
The Wronskian $PQ'-P'Q$ is proportional to $F$ by
\eqref{eq:endpoint}. Rescale $F$ so that
\begin{equation}\label{eq:endwr}
 F=PQ'-P'Q,\qquad P'Q''-P''Q'=\lambda F''.
\end{equation}
The constant in the second identity follows at once by substituting
\eqref{eq:endpoint} for the second derivatives.

\paragraph{Determining the two solutions.}
Write $p_i=[z^i]P$, $q_i=[z^i]Q$. For $i<j$ the contribution
of these indices to $P'Q''-P''Q'-\lambda F''$ is
\[
 (j-i)\big(ij-\lambda(i+j-1)(i+j-2)\big)
       (p_iq_j-p_jq_i)z^{i+j-3}.
\]
In degree zero this gives $q_3=0$. When $d=4$, degrees one
and two then give $q_4=p_3=0$.

For $d=3,4$ this gives $Q=z^2$ and $P=1+p_dz^d$. In particular
$F=2z-(d-2)p_dz^{d+1}$, with $p_d\ne0$ by simplicity. For $d=3$
the four points are a pole and an equilateral triangle at height $-1/3$
relative to this pole, by balance. They form a tetrahedron. For
$d=4$ there is also a point at infinity and we get an equatorial
square and both poles, hence an octahedron.

\subsection{Seven lines and a cubic vector field}\label{sec:cubicnormal}
Here $k=3$, $j=0$ and $s=3$. The binary quartic $G=U$ has
four simple roots disjoint from the zeros of $F$. By \eqref{eq:negODE}
and \eqref{eq:negpolar} we have
\[
 12GF''-36F'G'+42FG''=0,\qquad
 N_G(z)=\frac{G'}{4G-zG'}=\frac{h+c\bar z}{1+\bar h\bar z},
\]
where the last equality holds at each zero of $F$ and $c>|h|^2$.

By \cite[Lemma~5.11]{DP}, a projective involution interchanges
two pairs of roots of $G$.
Taking its fixed points to $0,\infty$ makes the involution
$z\mapsto-z$. The roots occur in opposite pairs, so after rescaling
$z$ and $G$ we have
\[
 G=z^4+az^2+1,\qquad a\ne\pm2 .
\]
In the differential equation, divide the operator on $F$ by two.
On the even powers of $z$ its matrix in increasing order is
\[
 \begin{pmatrix}
 42a&12&0&0\\
 252&-18a&72&0\\
 0&120&-30a&180\\
 0&0&36&6a
 \end{pmatrix}.
\]
Inversion exchanges the even and odd blocks. The determinant of
the displayed matrix is $136080(a^2+12)^2$, and its superdiagonal
shows that the nullity is at most one. Since $F$ is a nonzero
solution, $a^2=-12$. Changing $z$ to $\mathrm i z$
if necessary gives $a=2\mathrm i\sqrt3$. The four roots form a
regular tetrahedron in the standard round metric of this chart,
since their squares are $\mathrm i(-\sqrt3\pm2)$.
Sending a vertex to infinity and rescaling, we get $G=z^3-1$.
Substitution gives the two independent solutions of the linear
equation as the constant and linear terms in $t$ of
\[
                  F_t=z^7-14z^4-14z+3t(7z^3+2).
\]
Since infinity is a root of $G$, it cannot be a root of $F$.
Thus $F$ has degree seven in this chart, and we may normalise
it to be one of the $F_t$.

\paragraph{Inverting the polar map on the seven points.}
We shall see that the polar map of a second binary quartic must
send the seven images back to the original points. Indeed, write $x=(1,z)^{\mathsf T}$ and
let $\nabla G$ be the column of partial derivatives of the
homogeneous form. At each root of $F_t$ the polar equation says
\[
 \nabla G(x)\ \sim\ H\bar x,\qquad
 H=\begin{pmatrix}1&\bar h\\h&c\end{pmatrix},
\]
where $\sim$ denotes proportionality. Put
$J(y)=\overline G(H^{-1}y)$, with conjugation on the coefficients.
Then $J$ is nonzero. If $y=\nabla G(x)$, the chain rule gives
\[
 \nabla J(y)=(H^{-1})^{\mathsf T}\nabla\overline G(H^{-1}y)
       \ \sim\ \overline H^{-1}\overline{\nabla G(x)}
       \ \sim\ x ,
\]
since $H$ is Hermitian.

We show that no such $J$ exists. Write $s=z^3$, so that
$(y_0,y_1)=(s-4,3z^2)$. The polynomial
\[
             J_{y_1}(s-4,3z^2)-zJ_{y_0}(s-4,3z^2)
\]
must be divisible by $F_t$. On the monomials $y_0^{4-i}y_1^i$,
$i=0,\ldots,4$, the five polynomials, each rescaled by a nonzero
constant, are
\[
 -z(s-4)^3/3,\quad -(2s+1)(s-4)^2,\quad
 -z^2(s+2)(s-4)/3,\quad -z^4,\quad z^6 .
\]
Their remainders modulo $F_t$ are linearly independent. Indeed,
using $z^7=14z^4+14z-3t(7z^3+2)$, their coefficients in increasing
powers of $z$ are the columns of
\[
 \begin{pmatrix}
 4t&-16&0&0&0\\
 12&0&2t&0&0\\
 0&12t&-2&0&0\\
 16t&-52&0&0&0\\
 -30&0&7t&-1&0\\
 0&42t&-4&0&0\\
 7t&-13&0&0&1
 \end{pmatrix}.
\]
In a linear relation, subtracting four times the first row from
the fourth forces the second coefficient to vanish. The third,
second, fifth and last rows then show that all four remaining
coefficients vanish. This excludes a cubic vector field for seven lines.

\subsection{Conclusion of the local classification}\label{sec:completion}
\begin{proof}[Proof of Theorem~\ref{thm:list}]
Propositions~\ref{fekete} and~\ref{negfoliation} give equilibrium
and a polynomial vector field with $k+j\le\lfloor n/2\rfloor$.
Sections~\ref{lowdegrees}--\ref{sec:cubicnormal} exhaust these
possibilities and prove necessity.

\step{The converse.}
All configurations on the list are balanced, by the stated
latitudes of the polygons.

Fix $0<t<1$ and put $a=2t/n$. Since $0<2-na<2(1-a)$,
Troyanov's theorem \cite[Theorem~C]{Troyanov} gives a metric of
curvature $4$ on $\PP^1$ with cone angle $2\pi(1-a)$ at each
marked point. The construction of \cite[Theorems~1.8 and~1.9]{PK} lifts
this metric to a polyhedral K\"ahler cone of type $(1,1,1-t)$
on $\C^2$ with the same angles along the lines $L_i$.

Choose linear forms $\ell_i$ of norm one with kernel $L_i$.
Prescribing the volume form $\prod_i|\ell_i|^{-2a}\,dV_{\rm Eucl}$
determines the cone metric uniquely \cite[Proposition~1]{BorbonCone}.
Every unitary symmetry of the pencil permutes the $\ell_i$ up to
factors of modulus one, so preserves this volume form and hence the
metric. By \cite[Proposition~4.7]{PK} its Levi-Civita connection is
\[
 d-\sum_i A_i\,d\log\ell_i,\qquad
 \ker A_i=L_i,\quad \tr A_i=a,\quad \sum_i A_i=tI .
\]

If a nonidentity rotation about the point $L_i$ preserves the
configuration, $A_i$ commutes with a unitary lift of this rotation.
The lift has eigenlines $L_i$ and $L_i^\perp$, so $A_i=aP_i$.
For a great-circle polygon a half-turn works at each vertex, and
the rotation by one step works at either pole. For a tetrahedron
we can rotate about any vertex by $2\pi/3$. This leaves only the
polygon vertices in
$C_m$. For these vertices the differences $A_i-aP_i$ sum to zero
by balance. In a basis along the two poles they are conjugate by
diagonal matrices, hence have identical diagonal entries. These
entries must therefore vanish. Each difference kills $L_i$, whose
two coordinates are nonzero, so it vanishes as well. Thus the
Levi-Civita connection is \eqref{pencilconn}, proving admissibility.
\end{proof}
\section{Which pencils are reflection arrangements?}\label{recognition}
Each line in a Hermitian plane is the mirror of a reflection of
any given order greater than one. The question is whether one of
these reflections preserves the other lines of the pencil.
On the round sphere this amounts to finding a nonidentity
rotation about the corresponding point that preserves the
configuration. If such a rotation exists at each
of these points, the pencil is a reflection pencil by
Lemma~\ref{appcriterion} in Appendix~\ref{appendix}.

\begin{cor}\label{almost}
An admissible pencil of three to seven lines is a reflection
pencil unless it is $C_m$ with $4\le m\le6$. None of these
exceptional pencils is a reflection pencil.
\end{cor}
\begin{proof}
Consider the list of Theorem~\ref{thm:list}. A half-turn about a
vertex of a regular polygon on a great circle preserves the polygon
and interchanges its poles. At a pole we can rotate the polygon
by one step. A rotation through $2\pi/3$ about any vertex of a
regular tetrahedron permutes the other three vertices.

In $C_m$ with $m\ge4$, the latitude circle is the only circle
containing at least four points of the configuration. Any other circle contains at most
two polygon vertices and possibly the pole. Thus every rotation
preserving the configuration fixes the pole, and a rotation fixing
a polygon vertex as well must be the identity.
\end{proof}

\paragraph{Large pencils and the cases $C_4,C_5,C_6$.}
Return to a Hirzebruch arrangement with $d\ge2$. In the
Fubini--Study metric chosen in Section~\ref{unit}, the lines at
a double point are orthogonal, and all pencils of at least three
lines are admissible. If every pencil is a reflection pencil,
Theorem~\ref{localmirrors} finishes the proof. By Corollary~\ref{almost}
a pencil where this could fail either contains at least eight lines
or is one of $C_4,C_5,C_6$.

The spherical distance between two points is twice the angle between
the corresponding lines. Call two points \emph{close} if this
distance is at most $\pi/3$. In $C_m$ the spherical distance between
adjacent vertices is at most $2\pi/m$, so $C_6$ contains a close pair.
We shall show that a close pair forces a monomial arrangement, that
neither $C_4$ nor $C_5$ occurs, and that every pencil with at least
eight lines contains a close pair.

\section{The dual projective plane}\label{normals}
We now pass to the dual projective plane. Let $X$ be the set of
points dual to the lines of the arrangement. Using the Hermitian
metric of \eqref{balanceglobal}, we identify the point dual to
$\PP(H)$ with $\PP(H^\perp)$. Thus $[a]\in X\subset\PP(\C^3)$
corresponds to the line with equation $a^*v=0$.

Write $ab$ for the line through distinct points $a,b$.
A line $L$ containing at least two points of $X$ is a \emph{secant}.
Put $X_L=X\cap L$. By the points on $L$ we mean those of $X_L$.
We say that $L$ carries a configuration if $X_L$ is congruent to it.
If $L=\PP(W)$, the lines of the arrangement
corresponding to $X_L$ form the pencil through $\PP(W^\perp)$.
Thus the Hirzebruch property says that $N=|X|=3d$ and exactly $d+1$
secants pass through each point of $X$.

We use the same letter for a point and a unit vector representing it.
Two points are orthogonal if their representatives are orthogonal.
Put $P_a=aa^*$ and $b_a(x)=\tr(P_aP_x)=|a^*x|^2$. For a two-dimensional subspace $W$
write $P_W$ for orthogonal projection onto $W$. The Fubini--Study
distance between $a$ and $b$ is $\arccos|a^*b|$. The angle between
two lines is the distance between their dual points.

For $d\ge2$ each secant contains at most $d+1$ points of $X$ by
the multiplicity bound in Section~\ref{unit}. Thus $X$ is not contained
in a line. Equivalently, its unit representatives span $\C^3$.

We call the graph on $X$ joining distinct nonorthogonal points the
\emph{nonorthogonality graph}. For an essential irreducible arrangement
this graph is connected in any Hermitian metric. Otherwise the
components span mutually orthogonal subspaces, giving a direct sum
decomposition of the defining forms.

In terms of dual points, \eqref{balanceglobal} reads
\[
 S:=\sum_{a\in X} P_a=dI,\qquad
 S_L:=\sum_{a\in X_L}P_a=\frac{|X_L|}{2}P_W
 \quad\text{for every secant }L=\PP(W).
\]
The second identity is \emph{balance on $L$}. This is rank-two
balance \cite[Definition~2.14 and Corollary~4.1]{DPbalance}, called
point-balance in the real case \cite[Definition~1.2]{Borbon}. A balanced pair is orthogonal. For $a\in X_L$ and $k=|X_L|$, the
average of $b_a(x)$ over $x\in X_L\setminus\{a\}$ is $(k-2)/(2(k-1))$. It follows
that a balanced triple has all three values equal to $1/4$.

We can recover the incidence count from balance. Let
$X\subset\mathbb{CP}^2$ be a set of $N$ points not all on a line.
Suppose its nonorthogonality graph is connected and $X$ is balanced
on every secant.
Let $r_a$ be the number of secants through $a$. Grouping the points
of $X\setminus\{a\}$ by these secants gives
\[
 Sa=a+\sum_{L\ni a}(S_L-P_a)a
   =\left(1+\frac{N-1-r_a}{2}\right)a,
\]
since $\sum_{L\ni a}(|X_L|-1)=N-1$. Nonorthogonal eigenvectors of
$S$ have the same eigenvalue. By connectedness this holds for all
the unit representatives of $X$. They span $\C^3$, so $\tr S=N$ gives
\[
             S=\frac N3 I,\qquad r_a=\frac N3+1 .
\]
Thus balance on every secant already implies the Hirzebruch property.
For the same count in the real plane see
\cite[Lemma~3.3 and Proposition~3.4]{Borbon}. For essential irreducible
weighted arrangements in arbitrary dimension, rank-two balance
implies global balance \cite[Lemma~2.18]{DPbalance}.

\subsection*{Projection onto a secant}
Fix $L=\PP(W)$ and a unit vector $e$ spanning $W^\perp$. For
$a\in X_L$ and $x\in X\setminus L$ we use the following notation
throughout Sections~\ref{normals}--\ref{end}.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
$b_a(x)=|a^*x|^2$ & Squared modulus of the inner product\\
$T(x)=\|P_Wx\|^2=1-b_e(x)$ & Squared length of the projection onto $W$\\
$u(x)=[P_Wx]$ & Projected point on $L$ when $T(x)>0$\\
\bottomrule
\end{tabular}
\end{center}
Thus $b_a(x)=T(x)b_a(u(x))$ when $T(x)>0$. On a secant $K$ through $a$,
the nearest neighbours of $a$ are the points of $X_K\setminus\{a\}$
maximising $b_a$.

\Needspace{10\baselineskip}
\begin{lemma}[Nearest neighbour]\label{nearest}
If $a\in\secset$ and $y\in X\cap ax$ is distinct from $a$, then
\begin{equation}\label{height}
 \frac{1-T(y)}{1-T(x)}
 =\frac{1-b_a(y)}{1-b_a(x)}.
\end{equation}
Consequently, if $x$ maximises $T$ on $X\setminus L$, it is a
nearest neighbour of $a$ on $ax$. The maximum of $b_a(y)$ over
$y\in (X\cap ax)\setminus\{a\}$ is then $b_a(x)$.
This maximum belongs to $\{0,1/4\}\cup[1/3,1)$. The first two
possibilities occur only for a pair and a triple, respectively.
\end{lemma}
\begin{proof}
Complete $a$ to an orthonormal basis $a,c$ of $\Span(a,x)$.
Since $e\perp a$, we have $1-T(y)=b_e(c)b_c(y)=b_e(c)(1-b_a(y))$
and similarly for $x$.
The bound follows from the preceding average.
\end{proof}

\subsection{The separated secants}
As in Section~\ref{pencils}, we identify each secant $L=\PP(W)$
with the round unit sphere. We write $X_L=C_m$ if $X_L$ is congruent
to $C_m$, and similarly for $D_m$ and $B_m$.

Two distinct points $a,x\in X$ are \emph{close} if $b_a(x)\ge3/4$.
Equivalently, their Fubini--Study distance is at most $\pi/6$,
or their spherical distance on $ax$ is at most $\pi/3$. A secant is
\emph{separated} if it contains no close pair.

\Needspace{10\baselineskip}
\begin{prop}\label{separated}
Let $X\subset\mathbb{CP}^2$ be a finite set of points not contained
in a line, with connected nonorthogonality graph and balance on
every secant. Suppose that
for every separated secant $L$ with $|X_L|\le7$ the configuration
$X_L$ belongs to the following list.
\[
 \text{antipodal pair},\quad D_3,D_4,D_5,\quad B_3,B_4,B_5,\quad
 \text{regular tetrahedron},\quad C_4,C_5 .
\]
Then $|X_L|\le7$ for every separated secant $L$, and $X$ is
the set of points dual to the mirrors of a finite unitary reflection group.
If there is a close pair, the arrangement is one of the two monomial
families in Section~\ref{intro}, with $m\ge6$.
\end{prop}

To see that the hypotheses hold for a Hirzebruch arrangement with
$d\ge2$, choose coordinates orthonormal for the Hermitian metric
in \eqref{balanceglobal}.
A balanced pair is antipodal. Suppose $L=\PP(W)$ is separated and
$3\le|X_L|\le7$. The tangent directions of the corresponding pencil
are the lines $\ker(a^*|_W)$ for $a\in X_L$. These are orthogonal
in $W$ to the corresponding normal lines, so on the sphere they
give the antipodes of the points of $X_L$. The pencil is admissible
by Corollary~\ref{unitary}, so Theorem~\ref{thm:list} applies.
Each configuration in that theorem is congruent to its antipodal
configuration. Adjacent vertices of an $m$-gon are close for
$m\ge6$, also in $C_m$. This leaves precisely the displayed list.

\Needspace{12\baselineskip}
\begin{cor}\label{boundseven}
Let $V$ be a three-dimensional Hermitian space and let
$X\subset\PP(V)$ be a finite set of points not contained in a line.
If its nonorthogonality graph is connected and $X$
is balanced on every secant, then every separated secant contains at
most seven points of $X$. This bound is sharp. Moreover $X$ is the set of points
dual to the mirrors of a finite reflection group that is unitary
for the given metric.
\end{cor}
\begin{proof}
As we saw at the beginning of this section, balance implies
$|X|=3d$ and the Hirzebruch property for the dual arrangement.
Here $d\ge2$, since for $d=1$ the three points would be mutually
orthogonal. The given metric satisfies \eqref{balanceglobal}, so by uniqueness
in Section~\ref{unit} it induces the same Fubini--Study metric.
The preceding argument therefore verifies the hypotheses of
Proposition~\ref{separated} in this metric, giving both assertions.

For sharpness take $xyzF_5=0$ in the standard metric. The dual
coordinate lines carry regular pentagons with both poles.
The least spherical distance on each is $2\pi/5$. A secant joining
vertices of the pentagons on two different coordinate lines carries
an equilateral triple, since the quotient of two fifth roots of unity is a fifth
root of unity. Each remaining secant carries an orthogonal pair, so all
secants are balanced. The nonorthogonality graph is connected.
\end{proof}

The connectedness assumption matters. View a line $L=\PP(W)$ as a
unit sphere. Take the eight vertices of an inscribed cube and add
the point $\PP(W^\perp)$.
The cube is balanced and separated, and each other secant contains
just two points of $X$, which are orthogonal.

We now prove Proposition~\ref{separated}. If every secant is
separated, contains at most seven points of $X$ and carries
neither $C_4$ nor $C_5$,
each pencil is a reflection pencil. Otherwise we shall recover
three coordinate lines in the dual plane, each carrying a regular
polygon.

\section{Choosing an extremal secant}\label{choice}
Throughout Sections~\ref{choice}--\ref{phases} we assume only the
hypotheses of Proposition~\ref{separated}. Let $\mathcal B$ consist
of the secants containing a close pair, the secants of type $C_4,C_5$,
and the separated secants $L$ with $|X_L|\ge8$.
If $\mathcal B$ is empty we go directly to Section~\ref{end}.
Otherwise we assign to each $L\in\mathcal B$ the weight
\[
 w(L)=
 \begin{cases}
 4/5 &\text{if $X_L=C_4$},\\
 1 &\text{otherwise}.
 \end{cases}
\]
Among all $L=\PP(W)\in\mathcal B$ and $x\in X\setminus L$, minimise
\[
 \frac{1-\|P_W x\|^2}{w(L)} .
\]
We call a minimising pair $(L,x)$ \emph{extremal}
and $L$ an \emph{extremal secant}. For this fixed $L$, the points of
$X\setminus L$ nearest to $L$ are precisely those maximising
$T(x)=\|P_Wx\|^2$. We call them \emph{maximising points} and denote
the maximum by $T$. We have $T<1$ since $x\notin L$. If $T=0$,
every point outside $L$ would be orthogonal to every point of
$X_L$, contrary to connectedness.

Put $k=|X_L|$. We have $k\ge4$, since pairs and triples are separated.
For every maximising point $x$ and every $p\in X_L$,
Lemma~\ref{nearest} and balance give
\begin{equation}\label{sum}
 b_p(x)\in\{0,1/4\}\cup[1/3,1),\qquad
 \sum_{p\in X_L}b_p(x)=kT/2 .
\end{equation}

\step{Interchanging the secants.}
Fix such $x$ and $p$, and put $K=px$. If $K\in\mathcal B$, then for
every $r\in X_L\setminus\{p\}$ we have
\begin{equation}\label{swap}
 \boxed{\displaystyle b_p(x)\ge
 1-\frac{w(L)}{w(K)}\big(1-b_p(r)\big).}
\end{equation}
Indeed, $r\notin K$ since $K\cap L=\{p\}$. The squared distance
from the unit representative of $r$ to the plane $\Span(p,x)$
is $(1-T)(1-b_p(r))/(1-b_p(x))$, by resolving along $p$ and
its orthogonal complement. Equivalently, compute the Gram determinant
of $p,r,x$ in the two orders. Dividing by $w(K)$ gives at least
$(1-T)/w(L)$, as claimed.

\step{Rotations on the secant $px$.}
If $K\notin\mathcal B$, the list in Proposition~\ref{separated} gives
\begin{equation}\label{goodvalues}
 b_p(x)\in\{0,1/4,1/3\}\cup[1/2,1).
\end{equation}
The values $1/4$ and $1/3$ occur only for a triple and a tetrahedron, respectively.
In all cases a nontrivial rotation of $K$ about $p$ preserves $X_K$.
It is induced by $R_p(\lambda)=I+(\lambda-1)P_p$ for a root of
unity $\lambda\ne1$. This map preserves $W$ and fixes $e$, so
the image of $x$ is again a maximising point. The same holds
whenever such a rotation exists, including at the pole of a $C_m$.

For any such cyclic group of rotations, write $x'$ for the successive
images of $x$. For
$r\in X_L$ write $E=1-b_p(r)$ and $b=b_p(x)$. In orthonormal
coordinates of $W$ starting with $p$ the squared moduli of the
coordinates of $P_Wx$ are $b,T-b$, and those of $r$ are $1-E,E$.
Thus the values $b_r(x')$ have the form
\begin{equation}\label{orbitavg}
 b+(T-2b)E+2\sqrt{b(T-b)E(1-E)}\cos\theta ,
\end{equation}
where the angles are equally spaced. The mean of these values is $b+(T-2b)E$.

\subsection*{The choice of weight}
On $C_m$ the largest value of $b_p(r)$ for $r\ne p$ is
$(1-1/m)/2$ when $p$ is the pole.
At a polygon vertex for $m=4,5$ it is attained at both neighbours
and equals $1-d_m$, where
\[
 d_4=\frac{15}{32},\qquad d_5=\frac{3(5-\sqrt5)}{25},\qquad
 d_m=(1-m^{-2})\sin^2(\pi/m).
\]
In particular $1/2<1-d_m<11/16$ for both values of $m$.
The choice $w(L)=4/5$ for $X_L=C_4$ serves two purposes.
First suppose $w(L)=1$ and $p\in X_L$ has a neighbour $q$ with
$b_p(q)>1/2$. If $X_{px}=C_4$, then \eqref{swap} gives
$b_p(x)>1-(5/4)(1/2)=3/8$, so $p$ cannot be the pole of $X_{px}$.
Conversely, if $X_L=C_4$, $p$ is a vertex of the square and $w(px)=1$,
we obtain $b_p(x)\ge1-(4/5)d_4=5/8$.

Our aim in the next three sections is to prove $T\le1/2$ for each
of the three types of extremal secant.

\section{An extremal secant with a close pair}\label{close}
Suppose $L$ contains a close pair $a,q$. Put
$D=1-b_a(q)\le1/4$. For $p\in\{a,q\}$ the secant $px$ cannot
carry $C_4$ or $C_5$. Indeed \eqref{swap} would give
$b_p(x)\ge1-5D/4\ge11/16$. Thus if $b_p(x)<1-D$ we have
$px\notin\mathcal B$.

\begin{lemma}\label{two}
If $T>1/2$, then $b_a(x),b_q(x)\ge 1-D$ for every maximising point $x$.
\end{lemma}
\begin{proof}
Let $b$ be the least value at either of the two points, over all
maximising point $x$. Exchange $a,q$ if necessary so that $b=b_a(x)$.
If $b=0$, then $b_q(x)=TD$ lies strictly between $0$ and $1/4$,
which is impossible. Suppose $b<1-D$. By \eqref{swap} we have $ax\notin\mathcal B$. If $b\ge1/2$, the mean of the values at $q$ in
\eqref{orbitavg} is strictly less than $b$, a contradiction.
By \eqref{goodvalues} it remains to exclude $1/3$ and $1/4$.

Suppose one endpoint has value $1/3$ for some maximising point.
By \eqref{swap} the corresponding secant lies outside $\mathcal B$.
It is tetrahedral, so we have three angles
in \eqref{orbitavg}. One cosine is at most $-1/2$. Thus for the other
endpoint we obtain a value at most
\begin{align}
 \frac13+\left(T-\frac23\right)D
 -\sqrt{\frac{(T-1/3)D(1-D)}{3}}
 &\le \frac13-\frac{v(1-v)}2,
 &v&=\sqrt{(T-1/3)D}.\label{threefold}
\end{align}
Indeed $1-D\ge3/4$ and $T-2/3\le(T-1/3)/2$. As $0<v<1$, this
already rules out $b=1/3$.

If $b=1/4$, the secant $ax$ carries an equilateral triple. At $q$ the two
values given by the half-turn about $a$ have sum
\[
 \frac12+(2T-1)D\ \in\ (1/2,3/4).
\]
Both are at least $1/4$, so both are less than $1/2$. By \eqref{swap}
neither secant belongs to $\mathcal B$. Consequently at least one value is $1/3$,
and $(2T-1)D\ge1/12$. We can now use \eqref{threefold} at $q$.
Since $T<1$,
\[
 \frac1{18}\le\frac23(2T-1)D\le v^2<\frac16 .
\]
Hence $2/9<v<1/2$ and $v(1-v)>1/6$. We obtain a value strictly
less than $1/4$ at $a$, again contradicting minimality.
\end{proof}

\step{Summing over the secant.}
Assume $T>1/2$ and fix a maximising point $x$.
For each $p\in X_L$ with $b_p(x)>0$ we distinguish three cases.

If $px\notin\mathcal B$, we can rotate about $p$ on $px$.
By Lemma~\ref{two} the mean of the values at $a$ in
\eqref{orbitavg} is at least $3/4$. This mean is a convex combination
of $b_p(x)$ and $T-b_p(x)$. Since $b_p(x)\ge1/4$ and $T<1$, we have
$T-b_p(x)<3/4$, so $b_p(x)\ge3/4$.

If $px$ carries a $C_m$ with $m=4$ or $5$, the same rotation argument rules out
the pole, where the largest value is less than $1/2$.
Thus $p$ is a polygon vertex and $b_p(x)=1-d_m>1/2$ by
Lemma~\ref{nearest} and Section~\ref{choice}.

If $px$ has weight one, then by \eqref{swap},
$b_p(x)\ge b_p(r)$ for every $r\in X_L\setminus\{p\}$. Averaging gives
\[
 b_p(x)\ge\frac{k-2}{2(k-1)}.
\]
This last bound holds in all three cases. If all values are positive,
the estimates $b_a(x),b_q(x)\ge3/4$ and balance on $L$ give
\[
 \frac{kT}{2}=\sum_{p\in X_L}b_p(x)
 \ \ge\ \frac32+(k-2)\frac{k-2}{2(k-1)}
 =\frac{k}{2}+\frac1{2(k-1)},
\]
which is impossible.

Otherwise there is a unique $r\in X_L$ with $b_r(x)=0$. It is the
antipode of $u(x)$ on $L$. If $w(px)=1$, using this particular $r$
in \eqref{swap} gives
\[
 b_p(x)\ge b_p(r)=1-\frac{b_p(x)}{T},
 \qquad\text{so}\qquad b_p(x)\ge\frac{T}{1+T}>\frac T2 .
\]
Thus all positive values are greater than $T/2$, with two at least
$3/4$. Their sum is at least $3/2+(k-3)T/2>kT/2$, again impossible.
This proves $T\le1/2$ whenever $L$ contains a close pair.

\section{An extremal secant of type \texorpdfstring{$C_4$ or $C_5$}{C4 or C5}}\label{onepole}
Suppose $X_L=C_m$ with $m=4$ or $5$. We prove that here too
$T\le1/2$. Assume the contrary. Write $h=1/m$, $\rho=\sqrt{1-h^2}$,
$\theta=2\pi/m$ and $D=d_m$. Viewing $L$ as the unit sphere,
write $U$ and $A$ for the unit vectors corresponding to $u(x)$
and to a polygon vertex $a$, respectively. For every such vertex we have
\begin{equation}\label{gap}
 b_a(x)<1/2\quad\Longrightarrow\quad
 b_a(x)\in\{0,1/4,1/3\}.
\end{equation}
Indeed if $ax\in\mathcal B$, a neighbour of $a$ in \eqref{swap}
gives $b_a(x)\ge1-D>1/2$ unless $X_L=C_5$ and $X_{ax}=C_4$.
In that case it gives $b_a(x)\ge1-5d_5/4>1/2$ as well.
Hence \eqref{goodvalues}
applies, with a half-turn for $1/4$ and a rotation of order three
for $1/3$. We exclude the three low values in turn, each time for
\emph{all} maximising points.

\step{The case $b_a(x)=0$.}
Let $q,r$ be the next two vertices after $a$. Since $U=-A$, we have
\[
 b_q(x)=TD,\qquad b_r(x)=4TD\cos^2(\pi/m).
\]
Since $0<TD<1/2$, the first value is $1/4$ or $1/3$.
If it is $1/4$, the half-turn about $q$ gives a maximising point $x'$
with
\[
 b_r(x')=\tfrac12+(2T-1)D-4TD\cos^2(\pi/m)
         =h^2\sin^2(\pi/m)\in(0,1/4),
\]
contrary to \eqref{sum}. If $TD=1/3$ we must have $m=4$, since
$d_5<1/3$. Now $T=32/45$ and $b_r(x)=2/3$. By \eqref{orbitavg}
the other two values at $r$ under the three rotations about $q$ sum to
\[
 3\big(\tfrac13+(T-\tfrac23)D\big)-\tfrac23=\tfrac{19}{48}.
\]
One must vanish by \eqref{sum} and the other would violate \eqref{gap}.

\step{The case $b_a(x)=1/4$.}
Put $\delta=1-1/(2T)$, so $0<\delta<1/2$.
Use coordinates on the sphere in which the pole is $P=(0,0,1)$,
the vertex is $A=(\rho,0,-h)$, and its two neighbours are
$Q_\pm=(\rho\cos\theta,\pm\rho\sin\theta,-h)$.
The projected directions of $x$ and its image under the half-turn
about $a$ are
\[
 U_\pm=-\delta A\ \pm\big(v(h,0,\rho)+w(0,1,0)\big),
 \qquad \delta^2+v^2+w^2=1 .
\]
Neither is $-P$, since then $b_a(x)=T(1+h)/2>1/4$. We already excluded
zeros at polygon vertices. Thus for $R=P,Q_+,Q_-$ both
$R\cdot U_\pm$ are at least $-\delta$ by \eqref{sum}. Equivalently,
\[
 |R\cdot(v(h,0,\rho)+w(0,1,0))|\le\delta(1-R\cdot A).
\]
Using the pole, then subtracting the two neighbour expressions, gives
\[
 |v|\le\frac{1+h}{\rho}\delta\le\sqrt{5/3}\,\delta,\qquad
 |w|\le\rho\tan(\pi/m)\delta\le\delta .
\]
Consequently $1\le(11/3)\delta^2<1$, a contradiction.

\step{The case $b_a(x)=1/3$.}
Under rotation about $a$, one of the three values at a neighbour
is at most
\[
 \frac13+(T-\tfrac23)D-\sqrt{(T-1/3)D(1-D)/3}<\frac13.
\]
Indeed $D<1/2$ and $T-2/3\le(T-1/3)/2$ with $T-1/3<2/3$.
This contradicts \eqref{gap} and the two preceding exclusions.

\step{The pole.}
We now have $b_a(x)\ge1/2$ at every polygon vertex and for every
maximising point $x$. Hence $A\cdot U>0$ for all these vertices, since $T<1$.
Write $U=(U_1,U_2,U_3)$. If $U_1=U_2=0$, then $U_3=-1$. Otherwise the vertex nearest in azimuth to $-(U_1,U_2)$ gives
\[
 -hU_3>\rho\cos(\pi/m)\sqrt{1-U_3^2}.
\]
Hence $U_3<-1/2$. The value $T(1+U_3)/2$ at the pole is less than $1/4$, so
it vanishes. Thus \emph{every maximising point projects to the antipode
of the pole}.

\step{The final comparison.} Fix a polygon vertex $a$. We have $b_a(x)=T(1+h)/2<5/8$.
If $ax$ had weight one, \eqref{swap} would give
\[
 b_a(x)\ge 1-w(L)d_m\ge
          \min\{1-\tfrac45 d_4,1-d_5\}=\tfrac58.
\]
Thus either $X_{ax}=C_4$ or $ax\notin\mathcal B$.
Since $b_a(x)>0$, the secant $ax$ contains at least three points of $X$.
In each remaining configuration $a$ has at least two nearest neighbours.
By \eqref{height} another nearest neighbour $y$ is maximising too.
But $x,y$ then belong to the line joining $e$ to the antipode of
the pole. This antipode is outside $X_L$, so $xy$ cannot
pass through $a\in X_L$.
This contradiction proves $T\le1/2$ also when the extremal
secant carries a square or pentagon with one pole.

\Needspace{17\baselineskip}
\begingroup
\setlength{\abovedisplayskip}{6pt plus 1pt minus 1pt}
\setlength{\belowdisplayskip}{6pt plus 1pt minus 1pt}
\section{Separated secants with at least eight points}\label{large}
Suppose the extremal secant $L$ is separated and $k=|X_L|\ge8$.
We shall prove that $T\le1/2$. Identify the projective line $L$
with the unit sphere in $\R^3$ and denote each point of $L$ and
its unit vector by the same letter. Balance and separation give
\[
        \sum_{p\in X_L}p=0,\qquad p\cdot q<1/2\quad(p\ne q).
\]

Suppose to the contrary that $T>1/2$. Put
\[
 \delta=1-\frac1{2T}\in(0,1/2),\qquad \eta=1-2\delta>0 .
\]
For each maximising point $x$ consider the open spherical cap of
radius $\arccos\delta>\pi/3$ centred at the antipode $r=-u(x)$
of its projection onto $L$. We call any such $r$ a \emph{centre}.
Since $b_p(x)=T(1-r\cdot p)/2$, Lemma~\ref{nearest} gives
$r\cdot p\le\delta$ for every $p\in X_L$ distinct from $r$.
Thus the cap contains no point of $X_L$ except possibly $r$.

A point $p\in X_L$ on the boundary is a \emph{contact point} of
the cap centred at $r$. Then $b_p(x)=1/4$, so $X_{px}$ is an
equilateral triple. The half-turn about $p$ on $px$ sends $x$ to
another maximising point. By Section~\ref{choice} the corresponding
half-turn on $L$ sends $r$ to the centre
\begin{equation}\label{partner}
                         s=2\delta p-r .
\end{equation}
The caps centred at $r$ and $s$ are tangent at $p$, the midpoint
of the shorter great-circle arc from $r$ to $s$.

We first show that every point of $X_L$ other than $r$ and the
contact points of its cap lies in the opposite open hemisphere.
The main step is to exclude tetrahedra on the secants $px$.
We then find a centre outside $X_L$ and count the points of $X_L$
by comparing their azimuths about it.

\subsection{An angular gap}
With north pole $p$ on the unit sphere, the height of $y$ is
$p\cdot y$ and its \emph{depth} is $-p\cdot y$, which may be negative.
Consider two points of $X_L$ of depths $0\le b\le a<1$.
By separation their smaller azimuthal angle
$\phi$ satisfies
\begin{equation}\label{southgap}
 \cos\phi<\frac{1/2-ab}{\sqrt{(1-a^2)(1-b^2)}}
             \le\frac1{2\sqrt{1-a^2}} .
\end{equation}
Indeed the middle expression decreases with $b$ for $b\le a$.
In particular, if $a\le1/2$, then $\phi>3\pi/10$ since
$\cos(3\pi/10)>1/\sqrt3$. Whenever we order a subset of points by
azimuth, each successive gap is at least the smaller angle between
its endpoints. The gaps sum to $2\pi$.

\begin{lemma}\label{acute}
For every $p\in X_L$ there is a $q\in X_L$ with $0<p\cdot q<1/2$.
\end{lemma}
\begin{proof}
Take $p$ as north pole and suppose all other points have nonpositive height.
Write them as $-a_i p+v_i$, with $a_i\ge0$ and $v_i\perp p$.
By balance $\sum a_i=1$ and $\sum v_i=0$. By \eqref{southgap} there are at most
six points of depth $a_i\le1/2$. Since the depths sum to one,
only one can exceed $1/2$. Thus $k=8$ and exactly one point
has depth $M>1/2$.

If $M\le1/\sqrt2$, the two gaps incident to the deepest point exceed
$\pi/4$ by \eqref{southgap}, and the other five exceed $3\pi/10$.
Their sum exceeds $2\pi$. If $M=1$, the other six points lie on
the equator, contrary to separation.

Suppose then that $1/\sqrt2<M<1$. The six remaining depths sum to
$u=1-M<1/3$. We show that the six horizontal components nearly
cancel, leaving too little to balance the deepest point.

List their unit directions $w_i=v_i/|v_i|$ in cyclic order and
write $g_i$ for the gap from $w_i$ to $w_{i+1}$, with indices
modulo six. For a gap $g_i<\pi/3$ let $a$ be the larger of the two
depths. By \eqref{southgap},
\[
     \frac12<\cos g_i<\frac1{2\sqrt{1-a^2}}
                 \le\frac{1+a^2}{2}.
\]
Since $g_i>\pi/6$, the mean value theorem gives $\pi/3-g_i<a^2$.
Each depth occurs at most twice, and the six gaps average $\pi/3$.
Thus $\sum_i|g_i-\pi/3|\le4\sum_i a_i^2\le4u^2$.

Let $R$ rotate the horizontal plane by $\pi/3$ in the cyclic
direction. Since $I-R$ is an isometry,
\[
 \left|\sum_i w_i\right|
 =\left|\sum_i(w_{i+1}-Rw_i)\right|
 \le\sum_i|g_i-\pi/3|\le4u^2.
\]
Since $|w_i-v_i|=1-\sqrt{1-a_i^2}\le a_i^2$, we obtain
$|\sum_i v_i|\le5u^2<\sqrt{u(2-u)}$. But the right hand side is
the horizontal length of the deepest point, contrary to balance.
\end{proof}

For every $p\in X_L$ and every maximising point $x$, we now have
\begin{equation}\label{lowlarge}
          b_p(x)\in\{0,1/4,1/3\}\cup[1/2,1).
\end{equation}
Indeed, if $px$ belongs to $\mathcal B$ and has weight one,
\eqref{swap} and Lemma~\ref{acute} give $b_p(x)>1/2$.
If $X_{px}$ is of type $C_4$, the same argument gives $b_p(x)>3/8$,
so $p$ is a vertex and $b_p(x)=17/32$. In the remaining cases
\eqref{goodvalues} applies. In particular $1/3$ occurs only when
$X_{px}$ is a regular tetrahedron.

\subsection{Excluding tetrahedra on the secants \texorpdfstring{$px$}{px}}\label{sect:transverse-tetrahedron}
\begin{lemma}\label{lem:transverse-tetrahedron}
If $p\in X_L$ and $x$ is a maximising point, the points of
$X_{px}$ do not form a regular tetrahedron.
\end{lemma}
\begin{proof}
Suppose $X_{px}$ consists of the vertices $p,x_1,x_2,x_3$ of a
regular tetrahedron, with $x_1=x$. Rotation about $p$ through
$2\pi/3$ permutes the $x_i$, so all three are maximising.
The corresponding centres on $L$ are
\[
 r_i=\gamma p+\sqrt{1-\gamma^2}\,e_i,\qquad
 \gamma=1-\frac{2}{3T}=\frac{4\delta-1}{3}\in(-1/3,1/3),
\]
where the $e_i$ are unit vectors in $p^\perp$ at angles $2\pi/3$
to one another. Indeed $b_p(x_i)=1/3$, and the same rotation acts
on their projections onto $L$.

Let $h$ count the centres $r_i$ in $X_L$ and put
$Y=X_L\setminus\{p,r_1,r_2,r_3\}$. Take $p$ as north pole.
For each $y\in Y$ of depth $a=a(y)$ write $y=-a p+v$ with
$v\perp p$. By separation and balance,
\[
 a>-1/2,\qquad m:=|Y|\ge7-h,\qquad \sum_{y\in Y}a=1+h\gamma .
\]
We use the three caps to show that the sum of the depths
must be greater than $1+h\gamma$.

\step{The three caps.}
We have $r_i\cdot y\le\delta$ for each $i$. Some $y$ has $a\le1/2$,
since $m\ge4$ and the sum of the depths is less than two.
One of the $e_i$ makes an angle at most $\pi/3$ with its horizontal
component $v$. Hence
\[
 \delta\ge\max_i r_i\cdot y\ge-|\gamma|/2+\sqrt6/6 .
\]
This gives $\gamma>1/10$, since otherwise
$\delta+|\gamma|/2\le3/8$.

If $h\ge2$ and $r_i\in X_L$, we claim that $r_i\cdot y\le\gamma$
for every $y\in Y$. Choose $j\ne i$ so that the remaining centre
$r_l$ also belongs to $X_L$. Set $\xi=(3\gamma^2-1)/2$, the common
dot product of two distinct $r_i$. Then
\[
 b_{r_i}(x_j)=\frac T2(1-\xi)=\frac{1+\gamma}{2}
              \in(11/20,2/3).
\]
If $r_i\cdot y>\gamma$, we have $b_{r_i}(y)>b_{r_i}(x_j)$, so
by \eqref{swap} the secant $K=r_i x_j$ cannot have weight one.
By Lemma~\ref{nearest}, $x_j$ is a nearest neighbour of $r_i$ on
$K$. If $X_K=C_4$, we would have
$b_{r_i}(x_j)\le17/32<11/20$. The list in
Proposition~\ref{separated} thus leaves only $D_5$ and $B_5$
with $r_i$ an equatorial vertex. The half-turn about $r_i$ gives
a maximising point with centre
$2\xi r_i-r_j$. Its dot product with $r_l$ is $2\xi^2-\xi$,
strictly between $1/2$ and $1$ since $-1/2<\xi<-1/3$. This
contradicts the cap bound at $r_l$, proving the claim.

\step{Lower bounds on the depths.}
For every $y\in Y$,
\[
 e_i\cdot v\le\frac{\delta+\gamma a}{\sqrt{1-\gamma^2}}
 < A:=\frac{3/2+a}{\sqrt8}.
\]
Indeed the middle expression increases with $\gamma$, since
$3/4+a+\gamma/4>0$, and we have put $\gamma=1/3$ in the last
expression. For $h\ge2$ and $r_i\in X_L$, the claim improves the
bound to $e_i\cdot v<B:=(1+a)/\sqrt8$.

These three inequalities confine $v$ to an equilateral triangle
in $p^\perp$. A vertex at which two bounds $b,c$ are attained has
squared norm $4(b^2+bc+c^2)/3$ since $e_i\cdot e_j=-1/2$ for $i\ne j$.
Taking the farthest vertex gives
\[
 1-a^2<
 \begin{cases}
 4A^2 & h=0,1,\\
 4(A^2+AB+B^2)/3 & h=2,\\
 4B^2 & h=3.
 \end{cases}
 \qquad\text{Hence}\qquad
 a>
 \begin{cases}
 -1/10 & h=0,1,\\
 1/8 & h=2,\\
 1/3 & h=3.
 \end{cases}
\]
Indeed, since $a>-1/2$, the three quadratic inequalities give the
lower bounds $-1/2+\sqrt6/6$, $-5/12+\sqrt5/4$ and $1/3$.

\step{The three sectors.}
Divide the azimuths into three equal sectors centred at the $-e_i$.
Each sector contains at most one point of depth $a\le6/11$.
To see this, let $\theta\in[0,\pi/3]$ be the deviation of such a
point from the centre of its sector. The nearest $e_i$ gives
\[
 \cos(\pi/3-\theta)<\frac{3/2+a}{\sqrt{8(1-a^2)}}
       \le\frac{45}{2\sqrt{680}}<\cos(\pi/6).
\]
The middle expression increases with $a$ in this range.
Thus $\theta<\pi/6$, and for $a\le1/4$ we get $\theta<\pi/12$.

Suppose two such points lie in the same sector. If their depths
$a,b$ both lie in $[1/4,6/11]$, their dot product exceeds
\[
         ab+\tfrac12\sqrt{(1-a^2)(1-b^2)}>1/2,
\]
by concavity in each variable and evaluation at the four corners.
Otherwise their azimuths differ by less than $\pi/4$, so their
dot product exceeds
\[
        -\frac3{55}+\sqrt{\frac{85}{121}\frac{15}{16}\frac12}>1/2.
\]
Both conclusions contradict separation.

\step{The case $h\le1$.}
At least six points lie in $Y$, of which at most three
have depth at most $6/11$. Thus
\[
       \sum_{y\in Y}a>3\cdot\frac6{11}-\frac3{10}
                    >\frac43\ge1+h\gamma .
\]

\step{The case $h=2$.}
Suppose $r_1,r_2\in X_L$. In the sector about $-e_3$ we have
\[
 |v|/2\le\max(e_1\cdot v,e_2\cdot v)<(1+a)/\sqrt8 ,
\]
so $a>1/3$. Thus at most two points have depth at most $1/3$,
and at most three have depth at most $6/11$. Since $m\ge5$,
\[
       \sum_{y\in Y}a>2\cdot\frac6{11}+\frac13+2\cdot\frac18
                    >\frac53>1+2\gamma .
\]

\Needspace{8\baselineskip}
\step{The case $h=3$.}
Now $\sum_{y\in Y}v=0$ since $e_1+e_2+e_3=0$. For each $y\in Y$
consider the three positive numbers
\[
                   c_i(y)=1+a-\sqrt8\,e_i\cdot v .
\]
Since $\sum_i(e_i\cdot v)^2=3|v|^2/2$,
\[
 \sum_i c_i=3(1+a),\qquad
 \sum_i c_i^2=3(1+a)(5-3a).
\]
Thus $\max_i c_i\ge5-3a$, by dividing the second sum by the first.
On the other hand, for each fixed $i$ we have
$\sum_{y\in Y} c_i(y)=m+1+3\gamma<m+2$.

Since $m\ge4$, two points have a common maximising index $i$.
Their depths satisfy $a+b<2-(m-2)/3$, since every other depth
exceeds $1/3$. Their two contributions alone to the sum for $i$
are at least $10-3(a+b)>m+2$. This is the final contradiction.
\end{proof}

\subsection{A centre outside \texorpdfstring{$X_L$}{X\_L}}
Since $b_p(x)\ge1/2$ implies $r\cdot p\le-\eta$, \eqref{lowlarge}
and Lemma~\ref{lem:transverse-tetrahedron} leave three possibilities
for every centre $r$ and every $p\in X_L$,
\begin{equation}\label{capgap}
             p=r,\qquad r\cdot p=\delta,\qquad r\cdot p\le-\eta .
\end{equation}
Let $p$ be a contact point of the cap centred at $r$ and put
$s=2\delta p-r$ as in \eqref{partner}. For $y\in X_L\setminus\{p,r,s\}$,
\begin{equation}\label{contactbound}
         2\delta p\cdot y=r\cdot y+s\cdot y
                  \le\delta-\eta<2\delta^2 .
\end{equation}
Indeed both terms cannot equal $\delta$, since this would give
$p\cdot y=1$. In particular the only points of $X_L$ that can have
dot product $\delta$ with $p$ are $r$ and $s$.

\begin{lemma}\label{unmarked}
At least one centre lies outside $X_L$.
\end{lemma}
\begin{proof}
Suppose every centre belongs to $X_L$. By Lemma~\ref{acute}
and \eqref{capgap}, every cap has a contact point.

\step{The angle between any two centres exceeds $\pi/2$.}
Otherwise two distinct centres $r_0,r_1$ have dot product $\delta$.
The half-turn about $r_1$ sends $r_0$ to $r_2=2\delta r_1-r_0$,
again a centre in $X_L$, with $r_1\cdot r_2=\delta$.
Repeating, we advance on their great circle
in steps of $\arccos\delta\in(\pi/3,\pi/2)$. By finiteness the orbit
is a regular polygon. Separation allows at most five vertices and
the step size rules out orders at most four. Thus it is a pentagon.

At each vertex the caps centred at the two adjacent vertices are
tangent. By \eqref{contactbound} only these two vertices have dot
product $\delta$ with it. Since $k\ge8$, there is another point of $X_L$. By \eqref{capgap}
it has negative dot product with all five vertices, which is
impossible since their sum is zero.

\step{Counting centres and contacts.}
Let $c$ be the number of centres and $j$ the number of distinct
contact points. Since all centres lie in $X_L$, \eqref{contactbound}
shows that each contact point $p$ lies on the boundaries of
exactly two caps.
Their centres $r,s$ determine $p=(r+s)/(2\delta)$ and satisfy
$r\cdot s=2\delta^2-1<-1/2$. All other pairs of centres have
negative dot product. Expanding the square gives
\[
                   0\le\left|\sum_r r\right|^2<c-j .
\]
Vectors in $\R^3$ with pairwise negative dot products are affinely
independent. Indeed, an affine dependence would equate two convex combinations with
disjoint supports, whose dot product would be negative. Hence $c\le4$,
so $c+j\le7$. There is a point of $X_L$ which is neither a centre
nor a contact. It has negative dot product with every centre, so the
same argument gives $c\le3$.

\step{A spherical lune.}
Fix a contact point $p$ and let $r,s$ be the centres of the two
caps tangent at $p$.
The points $y$ on the unit sphere with $r\cdot y<0$ and
$s\cdot y<0$ form a lune of width less than $\pi/3$, since
$r\cdot s<-1/2$. Take the great circle through $r,s$ as equator.
The longitudes in the lune differ from that of $-p$ by less than
$\pi/6$. At most one point of $X_L$ in the lune has latitude at
least $\pi/6$. Indeed, for two such latitudes $\pi/6\le t\le u\le\pi/2$
the dot product is at least
\[
              \sin t\sin u+\tfrac12\cos t\cos u\ge1/2 ,
\]
by concavity in $u$ and evaluation at the endpoints. The same holds
at or below latitude $-\pi/6$. Thus, with at most two exceptions,
the points of $X_L$ in the lune have depth
$a(y)=-p\cdot y>\cos^2(\pi/6)=3/4$ relative to $p$. Any two points
of such depth are within $\pi/4$ of $-p$, so have positive dot product.

By balance,
\[
                 \sum_{y\in X_L\setminus\{p,r,s\}}a(y)=1+2\delta<2 .
\]
If there are just two centres, all the remaining points lie in
the lune. There are at least five, so at least three have depth
greater than $3/4$, a contradiction.

If $c=3$, there are exactly two contact points, since $j<c$ and
every cap has a contact point. Let $t$ be the third centre and
$q$ the second contact point. Interchanging $r,s$ if necessary,
we may suppose that the caps centred at $r$ and $t$ are tangent
at $q$. Then
\[
 a(t)=-\frac{r\cdot t+s\cdot t}{2\delta}>\frac12,\qquad
 a(q)=\frac{a(t)-\delta}{2\delta}>0 .
\]
The lune contains all points of $X_L$ except $p,r,s,q$, hence at
least four points, including $t$. At least two have depth greater
than $3/4$. Neither can be $t$, since $q$ is the only contact
point of its cap and $t$ has negative dot product with every
other point of $X_L$ in the lune. The sum of the depths therefore
exceeds $1/2+2(3/4)=2$, again a contradiction.
\end{proof}

\subsection{Counting azimuths}\label{azimuths}
Now take a centre $r\notin X_L$ as north pole and measure depth
relative to $r$. By \eqref{capgap} each $y\in X_L$ is either a
contact point of the cap centred at $r$, at height $\delta$, or a
southern point of depth $a=a(y)=-r\cdot y\ge\eta$. Write $m$ for
the number of contacts of this cap. By balance,
\begin{equation}\label{depthsum}
                  \sum_{r\cdot y<0} a(y)=m\delta .
\end{equation}
In particular there is a contact point $p$. The south pole $-r$
cannot lie in $X_L$, since its dot product with the centre
$s=2\delta p-r$ is $1-2\delta^2\in(\delta,1)$.

\step{At least three contacts.}
For two contacts $p,q$ with azimuthal angle $\phi$ we have
$p\cdot q=\delta^2+(1-\delta^2)\cos\phi$. Thus \eqref{contactbound}
gives
\begin{equation}\label{contactangle}
           \cos\phi\le 1-\frac1{2\delta(1+\delta)}<\frac13 .
\end{equation}
For a contact point $p$ and a southern point $y$ consider the
centre $s=2\delta p-r$. Unless $y=s$, we have $s\cdot y\le\delta$.
For the angle $\phi$ between the azimuths of $p$ and $y$ this gives
\begin{equation}\label{mixedangle}
 \cos\phi\le
 \frac{\delta-(1-2\delta^2)a}{2\delta\sqrt{1-\delta^2}\sqrt{1-a^2}}
 < \sqrt{\frac{1-a}{3(1+a)}} .
\end{equation}
The last inequality uses $1-2\delta^2>\delta$ and
$2\sqrt{1-\delta^2}>\sqrt3$.

Call a southern point \emph{shallow} if $a<1/2$ and \emph{deep}
otherwise. The possible exception $y=s$ is deep, since its depth
is $1-2\delta^2>1/2$. Thus the contacts and the shallow points have
all gaps greater than $3\pi/10$, by \eqref{southgap},
\eqref{contactangle} and \eqref{mixedangle}. There are at most six
of them, so there are at least two deep points. By \eqref{depthsum},
$m\delta\ge1$, hence $m\ge3$.

In fact $\delta>1/3$. Otherwise \eqref{contactangle} makes all
contact gaps greater than $\pi/2$, so $m=3$. The remaining five
or more points have depth at least $\eta\ge1/3$, contradicting
\eqref{depthsum}.

\step{The centres $2\delta p-r$ lie outside $X_L$.}
Suppose $s=2\delta p-r\in X_L$ for some contact point $p$.
For any other contact point $q$ put $t=2\delta q-r$.
We first show that $s\cdot t\le-\eta$.
If $s\cdot t=\delta$, then $s$ is a contact point of the cap
centred at $t$. As $s\cdot p=\delta$, \eqref{contactbound} forces $p=t$ or
$p=2\delta s-t$. The first is impossible since $r\cdot t<0$.
Taking the dot product of the second with $r$ gives
\[
          \delta=(1-2\delta)(1-2\delta^2)<\delta ,
\]
since $\delta>1/3$. This proves the assertion by \eqref{capgap}.

Now $s\cdot t=1-4\delta^2(1-p\cdot q)$. Thus the angle $\phi$
between the azimuths of $p$ and $q$ satisfies
\[
           \cos\phi\le 1-\frac1{2\delta^2(1+\delta)}<-\frac13 .
\]
Put $\alpha=\arccos(1/3)$. All contacts other than $p$ lie in an
arc of azimuths of length less than $2\alpha$ opposite $p$, and
their mutual gaps exceed $\alpha$ by \eqref{contactangle}. Hence
$m=3$. Since $3\delta<3/2$, there are exactly two deep points.
The contacts and shallow points therefore number exactly six.

In this cyclic list of six points every gap exceeds $3\pi/10$,
so every gap is less than $\pi/2$. Neither neighbour of $p$ is a
contact. Since there are two other contacts, one of them, say $q$,
is two places from $p$. Let $y$ be the intervening shallow point.
The distinct centres $s,t$ have the same azimuths as $p,q$,
respectively, and both have depth $1-2\delta^2>1/2$. Thus
$s\cdot y$ and $t\cdot y$ are positive, and both equal $\delta$
by \eqref{capgap}. Since $y$ is a contact point of the cap centred
at $t$ and $s\in X_L$, \eqref{contactbound} gives $s=2\delta y-t$.
But $(s+t)/2$ has depth $1-2\delta^2>\delta$, so it cannot equal
$\delta y$.

\step{Three contacts and two deep points.}
We may now use \eqref{mixedangle} for every contact and every
southern point. For two deep points of depths $a\ge b\ge1/2$
the same upper bound $\sqrt{(1-a)/(3(1+a))}$ holds for $\cos\phi$,
by setting $b=1/2$ in the middle expression of \eqref{southgap}.
Thus the contacts and deep points have all gaps greater than
$\alpha=\arccos(1/3)>\pi/3$. There are at most five of them, hence
exactly three contacts and two deep points.

If the greatest depth were at least $1/\sqrt2$, both gaps incident
to that point in this list would exceed $\beta=\arccos(1/4)$,
since $(\sqrt2-1)/\sqrt3<1/4$. But $2\beta+3\alpha>2\pi$.
Indeed, $2\beta$ and $2\pi-3\alpha$ lie in $(0,\pi)$ and
\[
        \cos(2\beta)=-7/8<-23/27=\cos(2\pi-3\alpha).
\]
Thus all depths are less than $1/\sqrt2$. Returning to all $k$
points, \eqref{southgap}, \eqref{contactangle} and \eqref{mixedangle}
give every gap greater than $\pi/4$. Since $k\ge8$, their sum
exceeds $2\pi$. This contradiction proves $T\le1/2$.
\endgroup

\section{The equality \texorpdfstring{$T=1/2$}{T = 1/2}}\label{eqcase}

\begin{lemma}\label{half}
For every extremal pair $(L,x)$ of Section~\ref{choice} we have $T=1/2$. The points of $X_L$ lie on one great circle,
possibly together with both poles of that circle.
\end{lemma}
\begin{proof}
Fix a maximising point $x$ and let $U$ be the unit vector
corresponding to $u(x)$ on the sphere.
Sections~\ref{close}--\ref{large} give $T\le1/2$. Thus some $p$ has $b_p(x)=1/4$. Otherwise \eqref{sum} gives $kT/2\ge(k-1)/3$,
since at most one value is zero. This is impossible
unless $k=4$, $T=1/2$ and the four values are $0,1/3,1/3,1/3$.
Then one point of $X_L$ is $-U$ and the other three have dot
product $1/3$ with $U$. Balance makes
them equally spaced on that latitude. This is a regular tetrahedron,
which is excluded by the choice of $L$.

For $b_p(x)=1/4$ the secant $px$ carries an equilateral triple. Let $x'$ be
the image of $x$ under its half-turn about $p$. It is also maximising.
For every $r\in X_L$ we have
\[
 b_r(x)+b_r(x')=\frac12+(2T-1)(1-b_p(r)).
\]
If $T<1/2$ the sum is less than $1/2$ for every $r\ne p$. One summand
must vanish for each such $r$, whereas each of $x,x'$ gives at most
one zero and $k-1\ge3$. Hence $T=1/2$. Each sum equals $1/2$, so
$b_r(x)$ is $0$, $1/4$ or $1/2$. Thus the points of $X_L$ lie on the equator
perpendicular to $U$ or at its poles, since $b_r(x)=(1+R\cdot U)/4$
where $R$ is the unit vector corresponding to $r$ on the sphere. Balance gives both poles or neither.
\end{proof}

\Needspace{10\baselineskip}
\section{The two monomial families}\label{phases}
\paragraph{Phases on the coordinate lines.}
On the sides of the coordinate triangle consider three finite sets
of points
\[
 [e_1-\zeta e_2]\quad(\zeta\in A),\qquad
 [e_1-\alpha e_3]\quad(\alpha\in B),\qquad
 [e_2-\beta e_3]\quad(\beta\in C),
\]
where the phases $\zeta,\alpha,\beta$ have modulus one and
$1\in A\cap B$. Suppose that the
line through any two of these points on different sides contains
a point of the third set. Then $A=B=C=\mu_m$, the group of $m$th
roots of unity for some $m$. For the general description of triangular
dual $3$-nets see \cite[Proposition~6 and Remark~2]{KNP}.

Indeed, the three displayed points are collinear exactly when
$\alpha=\zeta\beta$. Hence
\[
             BC^{-1}\subseteq A,\qquad AC\subseteq B,\qquad
             A^{-1}B\subseteq C .
\]
Taking $\zeta=1$ gives $B=C$. Now $1\in C$, so the first two
inclusions give $B=A$. The common finite set is closed under
quotients and is therefore a finite subgroup of the circle.

\Needspace{14\baselineskip}
\begin{prop}\label{monomial}
If $\mathcal B\ne\varnothing$, the arrangement is unitarily equivalent
to $F_m=0$ or $xyzF_m=0$ with $m\ge6$.
\end{prop}
\begin{proof}
Choose an orthonormal basis with $W=\Span(e_1,e_2)$ and $x=[e_1-e_3]$.
Let $A,B,C$ consist of the phases for which the corresponding points
above belong to $X$. Thus $A$ indexes the points of $X_L$ on the
equator of Lemma~\ref{half}. Since $k\ge4$ and at most two points
are poles, $A$ is nonempty. Adjust the phase of $e_2$ so that $1\in A$.
We have $1\in B$ by the choice of $x$.

Every point $y$ indexed by $B$ or $C$ is maximising and satisfies
$b_p(y)=1/4$ for each $p=[e_1-\zeta e_2]$ indexed by $A$. By
Lemma~\ref{nearest}, $X_{py}$ is an equilateral triple. The half-turn
$R_p(-1)$ exchanges $e_1$ and $\zeta e_2$ and fixes $e_3$, so the
third point belongs to the set on the remaining side.

For any two points of $X$ of the forms
$[e_1-\alpha e_3]$, $[e_2-\beta e_3]$ with $|\alpha|=|\beta|=1$,
their secant must contain a point of $X_L$. Indeed, the squared length of the
projection of $e_3$ onto their span is $2/3$, since a unit normal
to their span has all coordinates of equal modulus. Writing $K$ for
this secant, balance gives an average of $1/3$ for $b_{e_3}(y)$ over
$y\in X_K$. Outside $L$ we have $b_{e_3}(y)\ge1-T=1/2$.
Thus the intersection $[e_1-(\alpha/\beta)e_2]$ belongs to $X_L$.

The phase calculation above now gives $A=B=C=\mu_m$.
The resulting regular polygon with both poles or neither cannot be
$C_4$ or $C_5$. Indeed, $C_4$ and $C_5$ contain no antipodal pair
and do not lie on a great circle. Moreover a separated regular
polygon has at most five vertices, so with both poles it gives at
most seven points. Thus the only remaining possibility for $L\in
\mathcal B$ is that it contains a close pair. This implies $m\ge6$
and $w(L)=1$.

The other two coordinate lines also contain regular $m$-gons, so
they too have weight one. By extremality, each nonzero coordinate of a
unit representative of any point of $X$ has squared modulus at least
$1/2$. Thus there are at most two nonzero coordinates and if there are
two they have equal modulus. By balance on each coordinate line, $X$ contains
either all three coordinate points or none of them.
\end{proof}

\section{From the pencils to the reflection group}\label{end}

\begin{proof}[Conclusion of the proof of Proposition~\ref{separated}]
If $\mathcal B\ne\varnothing$, Proposition~\ref{monomial} gives
one of the two monomial arrangements, with $m\ge6$. The two
monomial groups in Section~\ref{intro} have precisely these mirrors.
The coordinate lines of the dual plane contain close pairs.
Any other secant meets each coordinate line just once, so contains
at most three points of $X$.

Suppose $\mathcal B=\varnothing$. For each secant $L$, the points of $X_L$
form an antipodal pair, a regular polygon on a great circle with both
poles or neither, or a regular tetrahedron. For each $a\in X_L$
some nontrivial rotation about $a$ preserves $X_L$, as in
Section~\ref{recognition}. The same rotations preserve the tangent
directions, which are the antipodes of the points of $X_L$.
Thus every pencil is a reflection
pencil by Lemma~\ref{appcriterion}. Theorem~\ref{localmirrors}
gives the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
A triangle is projectively equivalent to the coordinate triangle,
the mirror arrangement of the coordinate sign changes. For $d\ge2$
choose coordinates orthonormal for the Hermitian metric in
\eqref{balanceglobal}.
As explained in Section~\ref{normals}, Corollary~\ref{unitary}
and Theorem~\ref{thm:list} give the list on separated secants
with at most seven points. Proposition~\ref{separated} now gives
the required group. The normal lines span $\C^3$ and the
nonorthogonality graph of $X$ is connected,
so the group is irreducible by Lemma~\ref{full}.
\end{proof}

\Needspace{13\baselineskip}
\subsection*{Why the incidence bound forces stability}

Let $X\subset\PP(E)$ be the set of defining forms of $\mathcal H$
up to scale, where $E=(\C^{n+1})^*$. The span of a set of projective
points will mean the linear span of their representatives.
Put $r=\dim E$ and $h=N/r$.
The number $b(x)$ of secants through $x\in X$ is $b(H)$ for the
corresponding hyperplane. Stability means that for every nonzero
proper subspace $U\subset E$, the space $\PP(U)$ contains fewer
than $h\dim U$ points of $X$. It suffices to test spans of subsets of
$X$ by passing to their annihilators.

\begingroup
\setlength{\abovedisplayskip}{5pt plus 1pt minus 1pt}
\setlength{\belowdisplayskip}{5pt plus 1pt minus 1pt}
\begin{prop}\label{autostab}
If $\mathcal H$ is essential and irreducible and $b(x)\le N+1-2h$
for all $x\in X$, then $\mathcal H$ is stable and equality holds
at every $x$.
\end{prop}

\begin{proof}
The argument is inspired by the bound of Kroeker and Lund
\cite[\S\S2--3]{KL} on the number of secants through a point. Assume first that $X$ spans $E$. Among
proper subspaces $U\subset E$, including $0$, minimise
\[
              e=\frac{|B|}{r-\dim U},\qquad B=X\setminus\PP(U).
\]
Choose a minimiser of largest dimension. Taking $U=0$ gives $e\le h$.

\paragraph{Projection to the quotient.}
For $U\subsetneq T\subsetneq E$ our choice of $U$ gives
\[
   |X\setminus\PP(T)|>e(r-\dim T),\qquad
   |B\cap\PP(T)|<e(\dim T-\dim U).
\]
Thus the images of $B$ in
$\PP(E/U)$, counted with multiplicities, are stable.
By \cite[Proposition~2.5]{DPbalance}, with these multiplicities as
weights, we can choose a Hermitian metric on $E/U$ for which the
unit representatives $w_x$ of the images satisfy
$\sum_{x\in B}w_xw_x^*=eI$. This is automatic in dimension one.
Squaring and taking the trace gives
\[
      \sum_{\substack{x,y\in B\\x\ne y}}|\langle w_x,w_y\rangle|^2
             = |B|(e-1).
\]

\Needspace{15\baselineskip}
\paragraph{Counting pairs on the original secants.}
For each secant $L$ put $m=|X\cap L|$ and $t=|B\cap L|$. The ordered
pairs in $B\cap L$ contribute at least $t(m-2)/2$ to the sum.
Indeed, if $t=m$, the operator $\sum_{x\in B\cap L}w_xw_x^*$ has
trace $t$ and rank at most two. The trace of its square is at least
$t^2/2$, and the diagonal contributes $t$. If $0<t<m$, exactly
one point of $X\cap L$ lies in $\PP(U)$ and all the others project to
the same point of $\PP(E/U)$. The contribution is then $t(t-1)=t(m-2)$, strictly larger
than the bound if $m\ge3$.

On the secants through $x$, the sum of $m-1$ is $N-1$ since each
other point of $X$ is counted once. Thus the sum of $m-2$ is $N-1-b(x)$.
Summing the contributions of all secants gives
\[
  |B|(e-1)\ge\frac12\sum_{x\in B}\bigl(N-1-b(x)\bigr).
\]
Since $X$ spans $E$, we have $|B|>0$. Thus for every finite $X$ spanning $E$,
\[
 \max_{x\in X} b(x)\ \ge\ \frac1{|B|}\sum_{x\in B}b(x)
 \ \ge\ N+1-2e\ \ge\ N+1-\frac{2N}{r}.
\]
Now assume $b(x)\le N+1-2h$ for all $x\in X$. Equality holds throughout,
so $e=h$ and $b(x)=N+1-2h$ for every $x\in B$. By the strict inequality
above, the line joining a point of $B$ to a point of $X\setminus B$
contains no other point of $X$.

\paragraph{Where irreducibility enters.}
Of the $N+1-2h$ secants through each $x\in B$, exactly $N-|B|$
meet $X\setminus B$. Applying the bound just proved to $B$ in its
span of dimension $s$ gives
\[
      |B|+1-2h\ \ge\ |B|+1-\frac{2|B|}{s},
      \qquad\text{so}\qquad s\le\frac{|B|}{h}=r-\dim U.
\]
Since $B$ spans the quotient, $E=U\oplus\Span(B)$. Thus $X\setminus B$
spans $U$ and irreducibility forces $U=0$. Hence $B=X$ and equality
holds everywhere. By maximality of $\dim U$, every nonzero proper
$T\subset E$ satisfies $|X\setminus\PP(T)|>h(r-\dim T)$, equivalently
$|X\cap\PP(T)|<h\dim T$.
\end{proof}

\endgroup
\Needspace{39\baselineskip}
\subsection*{Reduction to the plane}

To apply Corollary~\ref{all} we need a single Hermitian metric
for which all the pencils are reflection pencils. This is why we
use Corollary~\ref{boundseven} in the reduction to three-dimensional
vector spaces. It recovers the reflection group in the given metric.

\begin{proof}[Proof of Theorem~\ref{mainhigher}]
By Proposition~\ref{autostab}, $\mathcal H$ is a stable Hirzebruch
arrangement. When $n=2$ we have $b(H)=N/3+1$ for every $H$, so
$N=3d$ with $d\ge2$ and Theorem~\ref{main} gives the conclusion.

Suppose $n\ge3$ and regard the members of $\mathcal H$ as hyperplanes
in $V=\C^{n+1}$. By \cite[Corollary~4.1]{DPbalance} we can choose a
Hermitian metric on $V$ for which the dual points are balanced
on every secant. Using this metric we identify $X$ with
$\{\PP(H^\perp): H\in\mathcal H\}\subset\PP(V)$. Essentiality
implies that the normal lines span $V$. The nonorthogonality graph
of $X$ is connected, since otherwise the mutually orthogonal spans
of its components would contradict irreducibility.

Fix a secant $L=\PP(W)$. The points of $X_L=X\cap L$ are dual
to the lines of the pencil in $W$ given by
\[
       \{\,H\cap W\mid H\in\mathcal H,\ W^\perp\subset H\,\}.
\]
By Corollary~\ref{all} it suffices to show that this is a reflection
pencil in $W$. If $X_L$ consists of just two points, they are
orthogonal by balance and the two sign changes suffice.

Suppose $X_L$ contains at least three points. Its nonorthogonality
graph is connected, since each point of $L$ has a unique antipode.

By connectedness of the graph of $X$, we can choose $b\in X\setminus L$
nonorthogonal to some point of $X_L$. Put
\[
                 U=\Span(W,b),\qquad Y=X\cap\PP(U).
\]
The arrangement in $\PP(U)$ dual to $Y$ is the localisation
obtained by taking the hyperplanes containing $U^\perp$ and intersecting
them with $U$. The graph of $Y$ is connected. Indeed,
$X_L\cup\{b\}$ is connected and spans $U$, so every other point of $Y$
is nonorthogonal to some point of this set.

For every secant $K$ of $Y$ we have $Y\cap K=X\cap K$.
Thus $Y$ is balanced on every secant for the metric induced on $U$.
By Corollary~\ref{boundseven}, $Y$ is the set of points dual to the mirrors
of a finite unitary reflection group on $U$. By Theorem~\ref{localmirrors}
the pencil at $p=\PP(U\cap W^\perp)$ is a reflection pencil.
Since $U=W\oplus(U\cap W^\perp)$ is an orthogonal direct sum,
the tangent plane at $p$ identifies isometrically with $W$.
The pencil at $p$ is then our original pencil in $W$.

Thus every pencil is a reflection pencil for the same metric on $V$.
Corollary~\ref{all} gives a finite unitary reflection group with
precisely the prescribed mirrors. Since $X$ spans $V$ and its
nonorthogonality graph is connected, the group is irreducible
by Lemma~\ref{full}.
\end{proof}

\clearpage
\appendix
\titleformat{\section}{\large\bfseries\color{ink}}{Appendix~\thesection.}{.45em}{}
\section{Local characterisation of reflection arrangements}\label{appendix}
\markboth{Appendix A. Local characterisation of reflection arrangements}{}

Give $\C^3$ a Hermitian inner product and $\mathbb{CP}^2$ the
induced Fubini--Study metric. By the \emph{pencil}
at an intersection point of a line arrangement we mean the tangent
lines to all members through that point, with the induced Hermitian
metric on the tangent plane. A \emph{reflection pencil} is the full
set of mirrors of a finite unitary reflection group in this plane.

\begin{theorem}\label{localmirrors}
A finite arrangement of lines in $\mathbb{CP}^2$ is the full
mirror arrangement of a finite unitary reflection group on $\C^3$
if and only if every pencil is a reflection pencil.
\end{theorem}

The same metric is used at every point. In particular, the lines
at a double point must be orthogonal. No reflection orders are
prescribed. The problem is to choose, for each line, one order that
works at all its intersection points.

One implication is immediate. Let $p=\PP(U)$ be an intersection
point, where $U\subset\C^3$ is one-dimensional. Take the subgroup
generated by the reflections whose mirrors contain $U$. It fixes $U$ pointwise. Its restriction to
$U^\perp$ is a reflection group, and every reflection in this group
extends by the identity on $U$ to a reflection of the original group.
The mirrors in $U^\perp$ therefore give exactly the pencil at the
point.

We give a geometric proof of the converse, independent of the
Hirzebruch property and of the classification of admissible pencils.
The last subsection extends the result to all ranks.

\subsection{Recognising the dual points of a reflection arrangement}\label{appcriterionsec}
In a Hermitian space $V$ the point dual to a hyperplane $H$ is
$\PP(H^\perp)$. We use the same letter for a projective point and
a unit representative. Orthogonality of points means orthogonality
of their representatives. Put $P_a=aa^*$ and
\[
              R_a(\lambda)=I+(\lambda-1)P_a,\qquad
              |\lambda|=1,\quad \lambda\ne1 .
\]
This reflection fixes $a^\perp$ pointwise and sends the vector $a$ to $\lambda a$.

\begin{lemma}\label{full}
Let $X\subset\PP(V)$ be a finite set of points whose representatives
span the Hermitian space $V$. Suppose the graph joining nonorthogonal
points is connected. If for each $a\in X$ some $R_a(\lambda_a)$ of
finite order preserves $X$, these reflections generate a finite
irreducible group whose mirrors are precisely the hyperplanes
$a^\perp$ for $a\in X$.
\end{lemma}
\begin{proof}
Let $G$ be this group and $S$ the set of all $G$-conjugates of
the chosen reflections. Since $gR_a(\lambda)g^{-1}=R_{ga}(\lambda)$
and $G$ preserves $X$, the set $S$ is finite. Thus $G$ is finite by
\cite[Proposition~2.17]{BCM}, and irreducible by
\cite[Lemma~2.16 and Proposition~2.19]{BCM}. For every mirror $H$ of
$G$, its pointwise stabiliser is generated by the elements of $S$
fixing $H$ pointwise \cite[Corollary~2.36]{BCM}. Hence some element of
$S$ has mirror $H$, so $\PP(H^\perp)\in X$.
\end{proof}

For a Hermitian plane $W$ we view the projective line $\PP(W)$
as a round unit sphere. The map $a\mapsto A=(2P_a-I)/\sqrt2$
identifies it with the unit sphere in the real space of traceless
Hermitian operators on $W$ with the trace inner product. Then
\[
                 A\cdot B=2|\langle a,b\rangle|^2-1 .
\]
Thus spherical distance is twice Fubini--Study distance, and
orthogonal points correspond to antipodes. The transformations
$R_a(\lambda)$ induce exactly the nonidentity rotations about the
axis through $A$.

\begin{lemma}\label{appcriterion}
Let $X\subset\PP(W)$ contain at least two points. The lines
$a^\perp$ for $a\in X$ form a reflection pencil if and only if
$X$ is finite and for each $a\in X$ some nonidentity rotation of
the sphere about $a$ preserves $X$.
\end{lemma}
\begin{proof}
A reflection group permutes the points dual to its mirrors. Conversely, two
points satisfying the condition must be antipodal, and the two sign
changes suffice. For three or more points the graph of nonorthogonal
pairs is connected. A rotation preserving the set has finite order,
since some positive power fixes every point of the set and at least
one of them lies off the axis.
Now apply Lemma~\ref{full}.
\end{proof}

\subsection{The dual plane and a nearest point}\label{appnormals}
Let $X\subset\PP(\C^3)$ be the set of points dual to the given lines.
A \emph{secant} $L=\PP(W)$ is a line containing at least two points
of $X$. Write $X_L=X\cap L$. Evaluating tangent maps on a unit vector
of $W^\perp$ identifies the tangent plane at $\PP(W^\perp)$ with
$W$. The lines of the pencil become $a^\perp\cap W$ for $a\in X_L$.
Thus the local assumption is exactly the rotation condition of
Lemma~\ref{appcriterion} on each secant.

Distinct connected components of the graph of nonorthogonal pairs
span mutually orthogonal spaces. We treat them separately, extending
the groups by the identity on the orthogonal complements. In
dimension one a single sign change suffices, and in dimension two
the conclusion is the local assumption. Hence we may suppose $X$ is not
contained in a line and the graph is connected.

We recall the projection argument here so that the appendix can
be read independently. Put $N=|X|$ and $b_a(x)=|\langle a,x\rangle|^2$.
For a secant $L$, consider the sum of the unit vectors on the sphere
representing the points of $X_L$. If there are just two, they are
antipodal. Otherwise the sum is fixed by rotations about two
different axes. In either case it vanishes, or equivalently
\[
                  \sum_{a\in X_L}P_a=\frac{|X_L|}{2}P_W .
\]
If $r_a$ secants pass through $a$, grouping the other points of $X$
by these secants gives
\[
 \left(\sum_{x\in X}P_x\right)a
      =\left(1+\frac{N-1-r_a}{2}\right)a .
\]
Nonorthogonal eigenvectors have the same eigenvalue. By connectedness
and the trace, $\sum_{x\in X}P_x=(N/3)I$ and $r_a=N/3+1$.

Fix a secant $L=\PP(W)$ and a unit vector $e$ spanning $W^\perp$.
For $x\in X\setminus L$
put $T(x)=\|P_W x\|^2$ and $u(x)=[P_W x]$ when $T(x)>0$.
Thus $b_a(x)=T(x)b_a(u(x))$ for $a\in X_L$ and $T(x)>0$.
For $a\in X_L$ and $y\in ax$ distinct from $a$ we have
\begin{equation}\label{appheight}
 \frac{1-T(y)}{1-T(x)}=\frac{1-b_a(y)}{1-b_a(x)} .
\end{equation}
Indeed, completing $a$ to an orthonormal basis $a,c$ of $\Span(a,x)$
gives $1-T(y)=b_e(c)(1-b_a(y))$ and similarly for $x$.
Consequently, if $x\in X\setminus L$ maximises $T$, then for
\emph{every} $a\in X_L$ it is a nearest neighbour of $a$ among
the other points of $X\cap ax$.
On a secant $K$ through $a$ with $|X_K|=k$, the average of $b_a$
over $X_K\setminus\{a\}$ is $(k-2)/(2(k-1))$ by balance.
The maximum is therefore zero for a pair, $1/4$ for an equilateral
triple and at least $1/3$ for $k\ge4$. For $k=3$, the three pairwise
values are equal since the three unit vectors on the sphere sum to zero.

\subsection{The possible pencils}\label{apppencils}
We first give a restriction which uses only balance on the
secants. As above, we assume that $X$ is not contained in a line
and its nonorthogonality graph is connected.

\begin{lemma}\label{appmoment}
View a secant $L$ as a round unit sphere. Suppose that $X_L$
contains a nonempty antipodally invariant subset $E$ satisfying
\begin{equation}\label{moment}
 \sum_{A\in E} A=0,\qquad
 \frac1{|E|}\sum_{A\in E}(A\cdot U)^2=\frac13
       \quad\text{for every unit vector }U .
\end{equation}
Then $E$ is a regular octahedron. Moreover, if $x\in X\setminus L$
minimises the distance to $L$, the point of the sphere representing
$u(x)$ belongs to $E$.
\end{lemma}
\begin{proof}
Choose $x$ with maximal $T=T(x)$ outside $L$. By connectedness
$0<T<1$. Write $U$ for the unit vector representing $u(x)$ on the
sphere. For $A\in E$, the smaller of the values of $b_a(x)$ at the
two endpoints $A,-A$ is
\[
                       \frac{T}{2}(1-|A\cdot U|).
\]
By the nearest neighbour argument this is zero or at least $1/4$.
Thus each $|A\cdot U|$ is either $1$ or strictly less than $1/2$.
By \eqref{moment} the first alternative must occur, so $U\in E$.
This holds for every maximising point $x$.

Write $|E|=2d$. If $d\ge4$, the mean of $(A\cdot U)^2$ over the
axes other than $\R U$ is $(d/3-1)/(d-1)\ge1/9$.
We can therefore choose an endpoint with $A\cdot U=-c$ and
$1/3\le c<1/2$. Then $0<b_a(x)=T(1-c)/2<1/3$, so $X_{ax}$ is an
equilateral triple. The half-turn $R_a(-1)$ fixes $e$ and sends
$x$ to the third point $x'$ of the triple. Thus $x'$ also maximises
$T$, so its projected direction $U'$ belongs to $E$. But
\[
                     U'\cdot U=2c^2-1\in(-1,-1/2),
\]
contradicting the bound on $|A\cdot U|$ for $A\in E$.
The axes span $\R^3$ by \eqref{moment}, so $d=3$. The mean
over the other two axes is then zero. Thus the axes are
orthogonal and $E$ is an octahedron.
\end{proof}

We now use the rotation condition on every secant.
Write $D_m$ for a regular $m$-gon on a great circle and $B_m$ for
the same polygon together with both poles, $m\ge3$.
In particular $B_4$ is an octahedron.

\begin{prop}\label{applist}
Every $X_L$ is an antipodal pair, a $D_m$, a $B_m$ or a regular
tetrahedron.
\end{prop}
\begin{proof}
Suppose $X_L$ has at least three points. Let $H$ be the finite group
of rotations preserving $X_L$. Each point of $X_L$ lies on a rotation
axis, so $X_L$ is a union of orbits of endpoints of axes. We use the classification of
finite rotation groups \cite[Proposition~11.5.2 and its proof]{Voight}.

A cyclic group would give only the two endpoints of one axis.
In the dihedral case the orbits are the two poles and two alternating
regular polygons on the equator. Taking either or both polygons,
with or without the poles, gives the asserted types. For the group
of order four the orbits are three mutually perpendicular antipodal
pairs, giving a pair, a square or an octahedron.

In the remaining cases $H$ preserves no unoriented axis. The orbit
sizes are $(4,4,6)$, $(6,8,12)$ or $(12,20,30)$. Since the antipodal
map commutes with $H$, only the two orbits of size four can fail to
be antipodally invariant. For every orbit $E$ we have
the identities \eqref{moment}, since the centroid is fixed by
$H$ and the second moment matrix is invariant and hence scalar.
A four-point orbit is a regular tetrahedron, since its Gram matrix is
$4/3$ times the projection onto the orthogonal complement of
$(1,1,1,1)$.

By Lemma~\ref{appmoment}, every antipodally invariant orbit
in $X_L$ must be an octahedron. The union of two opposite
tetrahedra also satisfies \eqref{moment}, so it cannot occur.
Fix $x\in X\setminus L$ nearest to $L$ and put $T=T(x)$. At most one octahedral
orbit is possible, since each must contain $u(x)$.

If the octahedron occurs with a tetrahedron, its axes are the
order-two axes of the tetrahedral group. They pass through midpoints
of opposite edges. By Lemma~\ref{appmoment} the point $U$ on
the sphere representing $u(x)$ is an endpoint of such an axis. Some
vertex $a$ of the tetrahedron has dot product $-1/\sqrt3$ with $U$.
Hence $0<b_a(x)=T(1-1/\sqrt3)/2<1/4$, since $T<1$. This contradicts the nearest neighbour bound and leaves
just the stated possibilities.
\end{proof}

\subsection{A tetrahedral pencil}\label{tet}
Let $a\in X_L$ and $x\in X\setminus L$. A rotation of $ax$ about
$a$ preserving $X\cap ax$ is induced by $R_a(\lambda)$ for some
$\lambda$. This transformation fixes $e$ and preserves $W$, so
it sends $x$ to a point of $X$ with the same value of $T$. For $T(x)>0$
it rotates the projected direction $u(x)$ about $a$ on $L$ as well.
We will use this to determine which rotations are possible.

Suppose $\secset=\{p_1,p_2,p_3,p_4\}$ is a regular tetrahedron. Write
$u_i$ for the antipode of $p_i$ on $L$. In particular
$b_{p_j}(u_i)=2/3$ for $j\ne i$.

\Needspace{11\baselineskip}
\begin{lemma}\label{tetlayers}
For each $x\in X\setminus L$ with $T(x)>0$ we have $u(x)=u_i$ for some
$i$. For each $j\ne i$ the possibilities are as follows.
\begin{center}
\begin{tabular}{@{}ccl@{}}
\toprule
$T(x)$ & $b_{p_j}(x)$ & Points of $X$ on $p_jx$\\
\midrule
$1/2$ & $1/3$ & A regular tetrahedron\\
$3/4$ & $1/2$ & A $B_3$ with $p_j$ a pole and $x$ on the equator\\
\bottomrule
\end{tabular}
\end{center}
\end{lemma}
\begin{proof}
We argue in decreasing order of $T$, treating all points at the same
value together. Fix $x$ with $T(x)=T>0$. Whenever $b_{p_j}(x)>0$, the
point $x$ is a nearest neighbour of $p_j$ on $p_jx$. For the largest
$T$ this is the nearest neighbour argument of Section~\ref{appnormals}. Otherwise a closer neighbour $y$
would have $T(y)>T$ by \eqref{appheight}. By induction $u(y)=u_i$ for
some $i$, and $i\ne j$ since $b_{p_j}(y)>0$. Thus the table applies
to $p_jy=p_jx$. In either row all neighbours nonorthogonal to $p_j$
are equidistant from it, a contradiction.

\step{The projected direction.}
Put $b_j=b_{p_j}(x)$. Some $b_j$ is at most $T/3$, since the regular
tetrahedron on the unit sphere contains the concentric ball of radius
$1/3$. Indeed, in the direction opposite to $u(x)$ some vertex has
scalar product at least $1/3$. If no $b_j$ vanishes, a smallest one,
say $b_1$, equals $1/4$ by the nearest neighbour argument of Section~\ref{appnormals}. Thus $3/4\le T<1$.
The secant $p_1x$ carries an equilateral triple. The half-turn about $p_1$
sends $x$ to a second point $x'$ with the same $T$.

Take coordinates in $W$ in which $p_1=(1,0)$ and the other three
vertices are $(1,\sqrt2\,\omega^j)/\sqrt3$, $j=0,1,2$, with
$\omega=\exp(2\pi i/3)$. The two projections have coordinates
$(\pm1/2,\sqrt{T-1/4}\,e^{i\theta})$ after a choice of common phase.
The six values of $b_{p_j}(x)$ and $b_{p_j}(x')$ for $j=2,3,4$ are
\[
 \frac{2T-1/4+\sqrt{2(T-1/4)}\cos(\theta+k\pi/3)}{3},
 \qquad 0\le k\le5 .
\]
One cosine is at most $-\sqrt3/2$, so the least value is less than
$1/4$. Here we used $(2T-1)^2<3(T-1/4)/2$ on $[3/4,1]$, which follows
by convexity from the endpoints. The nearest neighbour argument applies to both $x$ and $x'$ at this
level, so the least value is zero. But then
one projection has direction $u_j$ for $j\ne1$, giving
$b_{p_1}(x)=b_{p_1}(x')=2T/3$, contrary to $b_1=1/4$.
This proves that every point at this $T$ projects to one of the $u_i$.

\step{The rotations.}
Suppose $u(x)=u_i$ and $j\ne i$. Any rotation about $p_j$ preserving the set $X\cap p_jx$ sends $x$ to a point at the same $T$. Its
projection must be one of the three $u_k$ with $k\ne j$. These form
an equilateral triangle about $p_j$. The projected point is off the
rotation axis. Hence every nonidentity rotation in this group has angle $\pm2\pi/3$,
and the full group of such rotations has order three.
By the list in Proposition~\ref{applist}, this happens only at a tetrahedral vertex
or at a pole of $B_3$. Indeed an equatorial vertex admits a half-turn,
and the rotations at a pole of $B_m$ form a cyclic group of order $m$.
In the two cases $2T/3=b_{p_j}(x)$ is respectively $1/3$ and $1/2$.
This proves the table and completes the induction.
\end{proof}

\step{Counting the points.}
There are four possible projected directions and two possible positive
values of $T$. Balance determines how many points occur
in each direction.

\begin{prop}\label{tetglobal}
If there is a tetrahedral pencil, $X$ has either $12$ or $21$ points.
For each $a\in X$ there is a unitary reflection with mirror $a^\perp$ preserving $X$.
The reflections can be chosen of order three at each tetrahedral vertex
and each pole of a $B_3$, and of order two elsewhere. Every secant carries
an orthogonal pair, a tetrahedron or a $B_3$.
\end{prop}
\begin{proof}
By Lemma~\ref{tetlayers} the reflection $R_{p_j}(\omega)$ preserves the
whole set $X$. It preserves the original tetrahedron, acts on each
secant in the table and fixes all points orthogonal to $p_j$.
These rotations act transitively on the four directions $u_i$.

For each $i$ let $Y_i$ and $Z_i$ consist of the points projecting to
$u_i$ with $T=1/2$ and $T=3/4$, respectively. Write
$Y=\bigcup_i Y_i$, $Z=\bigcup_i Z_i$ and let $\delta$ indicate whether
$e\in X$. The four $Y_i$ have equal sizes, as do the four $Z_i$.
There is a point of positive $T$ by connectedness. Moreover $Y$ is
nonempty, since each $B_3$ in the table contains a pole opposite to
$p_j$, with $T=1/2$ by \eqref{appheight}.

The points of $X$ on $M_i=\PP(\Span(u_i,e))$ are those in $Y_i\cup Z_i$ and,
if present, $e$. When $\delta=1$ or $Z_i$ is
nonempty, this is a secant. Evaluating the balance identity for $M_i$ on $e$ gives
\[
 \frac{|Y_i|}{2}+\frac{|Z_i|}{4}+\delta
 =\frac{|Y_i|+|Z_i|+\delta}{2},
 \qquad\text{so}\qquad |Z_i|=2\delta .
\]
The conclusion also holds when $\delta=0$ and $Z_i$ is empty.
Evaluating the global identity on $e$ gives
\[
 \frac{|Y|}{2}+\frac{|Z|}{4}+\delta
 =\frac{4+|Y|+|Z|+\delta}{3}.
\]
Hence $|Y|=8$ and $|Z|=8\delta$. For each $i$, the set $X\cap M_i$
is either the orthogonal pair $Y_i$ or a set of five points. In the latter case
$b_e(z)=1/4$ for $z\in Z_i$, which excludes a regular pentagon.
Thus the five points form a $B_3$ with equator $\{e\}\cup Z_i$ and
poles $Y_i$.

Each $y\in Y_i$ lies on a tetrahedron by Lemma~\ref{tetlayers}.
Applying the first paragraph of the proof to that tetrahedron gives
$R_y(\omega)X=X$. If $e\in X$, then $R_e(-1)$ fixes $L$ pointwise
and preserves the $B_3$ on every $M_i$. For $y\in Y_i$ the reflection
$R_y(\omega)$ cycles the equator $\{e\}\cup Z_i$. Conjugating $R_e(-1)$
by $R_y(\omega)$ and its inverse gives the half-turns at both points of
$Z_i$. Thus every point of $X$ supplies a reflection preserving $X$.

For a given $p_j$, formula~\eqref{appheight} puts all other
vertices of a tetrahedron in the table at $T=1/2$. On a $B_3$
in the table it puts the equator at $T=3/4$ and the opposite
pole at $T=1/2$. Thus the six points of $Y\setminus Y_j$ lie in triples
on two tetrahedra through $p_j$. Together with $L$ this gives nine
tetrahedra. If $\delta=1$, the six points of $Z\setminus Z_j$ likewise
give two $B_3$'s with pole $p_j$ and opposite pole in $Y_j$.
Together with the four on the $M_i$ this gives twelve $B_3$'s.

To account for the remaining secants, put $k_K=|X_K|$. Counting
ordered pairs of distinct points of $X$ and then incidences gives
\[
 \sum_K k_K(k_K-2)
 =N(N-1)-N(N/3+1)=72+180\delta ,
\]
since $N=12+9\delta$. The secants just found contribute
$9\cdot4\cdot2+12\delta\cdot5\cdot3$, the entire sum. Hence every
remaining secant carries an orthogonal pair.
\end{proof}

\step{Remark.} The two arrangements are the Hesse and extended Hesse arrangements,
respectively. Indeed, by Lemma~\ref{full} the group is finite and
irreducible. Among its possible mirror arrangements with $12$ or
$21$ lines, only these two have nine quadruple points
\cite[\S3]{Hir}, \cite[\S5]{Panov}.

\Needspace{15\baselineskip}
\subsection{An odd polygon with its poles}\label{odd}
\begin{prop}\label{oddcase}
Suppose there is no tetrahedral pencil and $X_L=B_m$ for some
odd $m\ge3$. Then in suitable unitary coordinates the arrangement
has equation $xyz(x^m-y^m)(y^m-z^m)(z^m-x^m)=0$. For each pole $a$ there
is a reflection of order $m$ with mirror $a^\perp$ preserving $X$.
\end{prop}
\begin{proof}
Use orthonormal coordinates with $W=\Span(e_1,e_2)$, $e=e_3$ and
\[
 \secset=\{e_1,e_2\}\ \cup\
 \left\{v_\zeta=(e_1-\zeta e_2)/\sqrt2:\ \zeta\in\mu_m\right\},
 \qquad \mu_m=\{\zeta:\zeta^m=1\}.
\]
By the list in Proposition~\ref{applist}, for any secant $K$ and $p\in X_K$ we have
\[
 \max_{q\in X_K\setminus\{p\}}b_p(q)\in\{0,1/4\}\cup [1/2,1).
\]
Indeed the maximum on $D_r$ is $\cos^2(\pi/r)$, and on $B_r$ we have
$b_p(q)=1/2$ for a pole $p$ and an equatorial point $q$.

Choose $x\in X\setminus L$ with unit representative $(a,b,c)$
maximising $T=|a|^2+|b|^2$. By connectedness some point of
$X\setminus L$ is nonorthogonal to a point of $X_L$, so $0<T<1$.
Suppose both $a$ and $b$ are nonzero.
Since their squared moduli sum to less than one, the smaller is $1/4$
by the nearest neighbour argument of Section~\ref{appnormals}. Say $|b|^2=1/4$. The secant $e_2x$ carries an
equilateral triple, so $(a,-b,c)$ is also a maximising point.
The values at the $v_\zeta$ for these two points are
\[
 \frac{T}{2}+\frac{\sqrt{T-1/4}}{2}\cos(\theta+k\pi/m),
 \qquad 0\le k<2m ,
\]
for some $\theta$, since $m$ is odd. Their minimum is less than $1/4$.
Indeed one cosine is at most $-\sqrt3/2$, and
$(T-1/2)^2<3(T-1/4)/4$ for $1/2\le T\le1$.
The minimum must be zero. Thus $|a|=|b|=1/2$, and the next value
is $\tfrac12\sin^2(\pi/(2m))$, strictly between zero and $1/4$.
This contradiction proves that one coordinate vanishes.
All the equatorial values are now $T/2$, so $T=1/2$.

\step{The other points.}
For $p\in\secset$ and $y\in X\setminus L$, every point $z$ of $X\cap py$
other than $p$ lies outside $L$, hence $b_p(z)\le T(z)\le1/2$.
The only possibilities for $X\cap py$ with maximum at most $1/2$ at $p$ are pairs, $D_3$, $D_4$, $B_3$, $B_4$, or a $B_r$ viewed from
a pole. Thus $b_p(y)$ is zero or at least $1/4$.
If $0<T(y)<1/2$, applying this observation at the two poles shows
that at most one of the first two coordinates of $y$ can be nonzero.
Then all equatorial values equal $T(y)/2$, strictly between zero and
$1/4$, a contradiction. Thus every point of $X\setminus L$ except
possibly $e_3$ is a maximising point.

\step{The phases.}
Write the points of $X\setminus L$ other than $e_3$ as $[e_1-\alpha e_3]$
and $[e_2-\beta e_3]$, with $|\alpha|=|\beta|=1$. Each such point $x$ satisfies
$b_{v_\zeta}(x)=1/4$ for every $\zeta\in\mu_m$ and is a nearest
neighbour of $v_\zeta$ on their secant. Completing the equilateral triple gives
\[
 [e_1-\alpha e_3]\in X\quad\Longleftrightarrow\quad
 [e_2-(\alpha/\zeta)e_3]\in X\qquad(\zeta\in\mu_m).
\]
Conversely, two such points on different sides are nonorthogonal,
so their secant contains a third point of $X$. It meets the three
coordinate lines only at the original two points and $[e_1-(\alpha/\beta)e_2]$.
Thus $\alpha/\beta\in\mu_m$. It follows that the phases on both
sides fill the same coset of $\mu_m$. A change of phase of $e_3$
makes this coset $\mu_m$. Balance on $\PP(\Span(e_1,e_3))$ now
forces $e_3$ to be present, since the $m$ equatorial points
contribute equally to the two diagonal entries and $e_1$ is present.
Multiplying either of the first two coordinates by a primitive
$m$th root of unity preserves $X$.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{localmirrors}]
Propositions~\ref{tetglobal} and~\ref{oddcase} settle the cases
of a tetrahedron and of an odd polygon with both poles. In every
remaining case, Proposition~\ref{applist} shows that on each secant
$L$ the half-turn about any $a\in X_L$ preserves $X_L$. At an
equatorial vertex it interchanges the poles if present. At a pole
it preserves the even polygon. Thus for every $a\in X$, the single
reflection $R_a(-1)$ preserves $X_L$ for every secant $L$ through $a$
and hence all of $X$. Lemma~\ref{full} gives the required group.
\end{proof}

\paragraph{Why double points matter.}
If the hypothesis is imposed only at points of multiplicity at least
three, the result fails even for arbitrarily many lines. Start with
three concurrent lines making pairwise angles of $\pi/3$. Add lines
in general position so that no further triple points arise. We can
choose two of the added lines to meet at an angle less than $\pi/2$.
This double point rules out a unitary mirror arrangement.

\Needspace{14\baselineskip}
\subsection{Higher rank}\label{higher}
For a central arrangement in a Hermitian space, the pencil at a
codimension-two intersection $F$ consists of the lines $H\cap F^\perp$
for the hyperplanes $H$ containing $F$. To see why the plane
case suffices, fix a hyperplane with dual point $a$. If on some
secant through $a$ the half-turn about $a$ does not preserve the
set of dual points, that secant determines a rotation order that
works on every secant through $a$.

\begin{cor}\label{all}
A finite central arrangement in a Hermitian space is the full mirror
arrangement of a finite unitary reflection group if and only if every
pencil at a codimension-two intersection is a reflection pencil.
\end{cor}
\begin{proof}
The forward implication follows by restricting to $F^\perp$ the
group generated by the reflections fixing $F$ pointwise.
Conversely, let $X$ be the set of points dual to the hyperplanes.
As in the plane, we may treat the components of the nonorthogonality
graph separately. Thus we may assume that the normal lines span
the space and the graph is connected.
Ranks one and two are immediate.

For each three-dimensional space $U$ spanned by normal lines,
the set $X\cap\PP(U)$ inherits the hypothesis on every secant.
Fix $a\in X$. If every secant through $a$ admits a half-turn about
$a$, then $R_a(-1)$ preserves $X$. Otherwise choose a secant
$L=\PP(W)$ through $a$ where this fails. Then $X_L$ contains at least
three points, so its nonorthogonality graph is connected.

For any $b\in X\setminus L$ nonorthogonal to some member of $X_L$,
put $U=\Span(W,b)$. Such a $b$ exists by connectedness. The graph
of $X\cap\PP(U)$ is connected, since $X_L\cup\{b\}$ is a connected
spanning set in $U$. By Proposition~\ref{applist}, either $X_L$ is
a tetrahedron, or $X_L=B_m$ with $m$ odd and $a$ a pole.

Choose $\lambda$ a primitive root of unity of order three in the
first case and of order $m$ in the second. This choice depends only
on $X_L$ and $a$. Propositions~\ref{tetglobal} and~\ref{oddcase}
show that $R_a(\lambda)$ preserves every such section. Indeed,
if the section contains a tetrahedron, the only possible $B_m$
is $B_3$, and its poles also have order three. Taking powers allows
us to use any primitive root of unity of the indicated order.

This accounts for every $b$ outside $L$ nonorthogonal to $a$.
All points orthogonal to $a$ are fixed. Hence $R_a(\lambda)$ preserves
$X$, and Lemma~\ref{full} finishes the proof.
\end{proof}

\paragraph{Use of artificial intelligence.}
We used OpenAI's ChatGPT to develop the mathematical arguments,
prepare the manuscript and check polynomial identities.
We used Anthropic's Claude to review earlier drafts. These reviews
suggested several simplifications, including the common degree count
in Section~\ref{degcount}, and raised the question of excluding
large separated secants geometrically.


\clearpage
\markboth{References}{References}
\begin{thebibliography}{99}
\small
\setlength{\itemsep}{3pt}
\setlength{\parskip}{0pt}
\setlength{\parsep}{0pt}
\item[] For works with an arXiv link, numbering refers to the indicated version.
\bibitem{Fekete}
D.~Armentano, L.~Bentancur, F.~Carrasco, M.~Fiori, M.~Vald\'es and M.~Velasco,
Characterization of logarithmic Fekete critical configurations of at most
six points in all dimensions, \emph{J. Symbolic Comput.} \textbf{137}
(2026), 102570, \arxiv{2502.10152v3}.
\bibitem{BCM}
M.~Brou\'e, R.~Corran and J.~Michel, Cyclotomic root systems and bad primes,
\emph{Adv. Math.} \textbf{325} (2018), 375--458, \arxiv{1704.03779v2}.
\bibitem{CHL}
W.~Couwenberg, G.~Heckman and E.~Looijenga,
Geometric structures on the complement of a projective arrangement,
\emph{Publ. Math. Inst. Hautes \'Etudes Sci.} \textbf{101} (2005), 69--161.
\bibitem{BorbonCone}
M.~de Borbon, Singularities of plane complex curves and limits of
K\"ahler metrics with cone singularities. I: Tangent cones,
\emph{Complex Manifolds} \textbf{4} (2017), 43--72, \arxiv{1607.08230v2}.
\bibitem{Borbon}
M.~de Borbon, Point-balanced arrangements in the real projective
plane and the Hirzebruch property, \arxiv{2610.09826v1}.
\bibitem{BorbonKE}
M.~de Borbon, K\"ahler--Einstein cone metrics and parabolic bundles,
\arxiv{2609.24597v1}.
\bibitem{DP}
M.~de Borbon and D.~Panov, Dunkl connections on $\C^2$ and spherical
metrics, \emph{Ann. Fac. Sci. Toulouse Math.} (6) \textbf{33} (2024), 937--979.
\bibitem{DPcone}
M.~de Borbon and D.~Panov, Polyhedral K\"ahler cone metrics on
$\C^n$ singular at hyperplane arrangements, \arxiv{2106.13224v1}.
\bibitem{DPMY}
M.~de Borbon and D.~Panov, A Miyaoka--Yau inequality for hyperplane
arrangements in $\mathbb{CP}^n$, \emph{J. Lond. Math. Soc.} (2)
\textbf{113} (2026), no.~4, e70525, \arxiv{2411.09573v3}.
\bibitem{DPn}
M.~de Borbon and D.~Panov, Polyhedral K\"ahler metrics on
$\mathbb{CP}^n$, \arxiv{2510.17447v2}.
\bibitem{DPbalance}
M.~de Borbon and D.~Panov, The Hirzebruch quadratic form of a
hyperplane arrangement and flat logarithmic connections,
\arxiv{2601.15430v2}.
\bibitem{DPR}
J.~M.~Douglass, G.~Pfeiffer and G.~R\"ohrle, Invariants and semi-invariants
in the cohomology of the complement of a reflection arrangement,
\emph{Math. Ann.} \textbf{392} (2025), 2803--2851.
\bibitem{Hir}
F.~Hirzebruch, Algebraic surfaces with extreme Chern numbers
(report on the thesis of Th.~H\"ofer, Bonn, 1984),
\emph{Russian Math. Surveys} \textbf{40} (1985), no.~4, 135--145.
\bibitem{KN}
D.~Khavinson and G.~Neumann, On the number of zeros of certain rational
harmonic functions, \emph{Proc. Amer. Math. Soc.} \textbf{134} (2006),
1077--1085.
\bibitem{KNP}
G.~Korchm\'aros, G.~P.~Nagy and N.~Pace, 3-Nets realizing a group in a
projective plane, \emph{J. Algebraic Combin.} \textbf{39} (2014), 939--966.
\bibitem{KL}
M.~E.~Kroeker and B.~Lund, Ordinary lines, point degrees, and matroid density,\newline
\arxiv{2610.21415v1}.
\bibitem{Moc}
T.~Mochizuki, \emph{Kobayashi--Hitchin correspondence for tame harmonic
bundles and an application}, Ast\'erisque \textbf{309} (2006).
\bibitem{MP}
G.~Mondello and D.~Panov, Spherical metrics with conical singularities
on a 2-sphere: angle constraints, \emph{Int. Math. Res. Not. IMRN}
2016, no.~16, 4937--4995, \arxiv{1505.01994v1}.
\bibitem{DLMF}
F.~W.~J.~Olver and R.~Wong, Asymptotic approximations,
\emph{NIST Digital Library of Mathematical Functions}, Chapter~2,
\href{https://dlmf.nist.gov/2.7}{\S2.7, Differential equations}.
\bibitem{PK}
D.~Panov, Polyhedral K\"ahler manifolds,
\emph{Geom. Topol.} \textbf{13} (2009), 2205--2252.
\bibitem{Panov}
D.~Panov, Real line arrangements with the Hirzebruch property,
\emph{Geom. Topol.} \textbf{22} (2018), 2697--2711.
\bibitem{ST}
G.~C.~Shephard and J.~A.~Todd, Finite unitary reflection groups,
\emph{Canad. J. Math.} \textbf{6} (1954), 274--304.
\bibitem{Simpson}
C.~T.~Simpson, Constructing variations of Hodge structure using
Yang--Mills theory and applications to uniformization,
\emph{J. Amer. Math. Soc.} \textbf{1} (1988), 867--918.
\bibitem{Troyanov}
M.~Troyanov, Prescribing curvature on compact surfaces with conical
singularities, \emph{Trans. Amer. Math. Soc.} \textbf{324} (1991), 793--821.
\bibitem{Voight}
J.~Voight, \emph{Quaternion Algebras}, Graduate Texts in Mathematics
\textbf{288}, Springer, Cham, 2021.
\end{thebibliography}
\end{document}